\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\operatorname N}
\newcommand{\sig}{\operatorname s}
\newcommand{\LM}{\operatorname{LM}}
\newcommand{\LT}{\operatorname{LT}}
\newcommand{\LC}{\operatorname{LC}}
\newcommand{\Nil}{\operatorname{Nil}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{An Algebraic Proof of Hilbert Nullstellensatz over Rationals}
\author{%
Liang Zhang\thanks{Corresponding author: \href{mailto:liang.zhang@unidt.com}{\texttt{liang.zhang@unidt.com}}}
\and
Xiaohua(Michael) Xuan\thanks{Email: \href{mailto:michael.xuan@unidt.com}{\texttt{michael.xuan@unidt.com}}}%
}
\date{}

\begin{document}
\maketitle

\begin{abstract}

We, with the aid of AI, prove a finite approximate form of the weak Nullstellensatz over
the Gaussian rationals: Let $f_1,\ldots,f_m$ be polynomials in
$n$ variables with rational complex coefficients. If there are no polynomials $g_1,\ldots,g_m$
in the same variables with rational complex coefficients such that $1=g_1f_1+\cdots+g_mf_m$. (A
finite Gr\"obner basis computation decides whether such polynomials exist.), then, for any
positive rational number $\varepsilon$, there exists a pont $z$ with $n$ rational complex coordinates such that
\[
 \sum_{j=1}^{m}\N(f_j(z))<\varepsilon^2,
\]
where $\N(a+ib)=a^2+b^2$. The proof is constructive and relis only on finite rational arithmetics without using real numbers or infinite sets concepts, and extends authors' earlier one-vaiable result on Fundemental Theorem of Algerba to several-varaibles case.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}

The existence of polynomial zeros is central to algebra.  In one
variable, the Fundamental Theorem of Algebra has a history that includes
Gauss's dissertation of 1799 \cite{BasuVelleman2017}.  In 1893 Hilbert proved the Nullstellensatz in his work on invariants~\cite{Hilbert1893}, linking polynomial ideals to their common zeros.  Its early development
through elimination and ideal theory is surveyed in \cite{Stevens2023}.

Gr\"obner bases make ideal membership and elimination computational
\cite{BeckerWeispfenning}.  This raises a foundational question: how much
of a polynomial existence theorem follows from finite algebraic data
and explicitly justified finite operations?

Motivated by Wildberger's emphasis on finite objects and rational
arithmetic \cite{Wildberger2005,WildbergerFTA}, the first paper in this
series \cite{FiniteFTA} gave a finite rational proof of an approximate version of
the Fundamental Theorem of Algebra.  Here we extend this approach to
several variables: a proper polynomial ideal admits rational complex
points where its given generators are simultaneously as small as
prescribed.  Algebraic types are interpreted through finite data,
without completed infinite collections or limiting processes.

Section~\ref{sec:finite-setting} introduces the finite setting and states
the main theorem.  Sections~\ref{sec:finite-bounds}--\ref{sec:groebner}
develop the elementary estimates and polynomial reduction tools.
Sections~\ref{sec:finite-quotient}--\ref{sec:primitive} reduce the problem
to a finite-dimensional algebra and then to one polynomial in one
variable.  Sections~\ref{sec:univariate}--\ref{sec:main-proof} use the
first paper's approximation result to obtain simultaneous approximation
and complete the proof.  The appendices supply the detailed arguments
for the trace pairing, square-free reduction, and primitive-element
construction.

\section{Finite setting and statement}\label{sec:finite-setting}

We write $x\mathrel{:}T$ to mean that $x$ is of type $T$.
For an explicit finite list or set $E$, $x\in E$ denotes membership in $E$.
For an explicit finite list or set $E$, the notation $E\subseteq T$
(also $E\subset T$) asserts that each listed entry is of type $T$.

A \emph{rational complex number} (\emph{Gaussian rational}) is a pair
$a,b\mathrel{:}\Q$, written $a+ib$, with $i^2=-1$.  We denote this type by $K$.
For $u=a+ib\mathrel{:} K$, write
\[
 |a|:=\max\{a,-a\}\quad(a\mathrel{:}\Q),\qquad
 \bar u:=a-ib,
 \qquad \N(u):=u\bar u=a^2+b^2,
 \qquad \sig(u):=|a|+|b|.
\]

The notation $j\mathrel{:}\mathbb N$ means that $j$ is a nonnegative integer.
For a type $T$ and a specified nonnegative integer $\ell$, $T^\ell$ denotes
the type of $\ell$-tuples with entries of type $T$; $T^0$ has the single
empty tuple.  Subscripts $>0$ and $\ge0$ impose the indicated rational
or integer inequalities.  The notation $u\mathrel{:} K^\times$ means
$(u\mathrel{:} K)\land(u\ne0)$.
A polynomial of type $K[X]=K[X_1,\ldots,X_n]$ is specified by its
finite list of nonzero terms with coefficients of type $K$.

For $\alpha=(\alpha_1,\ldots,\alpha_n)\mathrel{:}\mathbb N^n$, define
\[
 X^\alpha:=X_1^{\alpha_1}\cdots X_n^{\alpha_n},
 \qquad |\alpha|:=\alpha_1+\cdots+\alpha_n.
\]
For nonzero $f=\sum_\alpha c_\alpha X^\alpha\mathrel{:} K[X]$, define
\[
 \deg f:=\max\{|\alpha|:c_\alpha\ne0\}.
\]
A bound such as $\deg f<d$ or $\deg f\le d$ includes the zero polynomial
by convention; when $\deg f$ is used as an integer, $f$ is nonzero.
We set $0^0=1$ in finite polynomial evaluations.

A datum of rational-function type $K(X)$ is represented by $f/g$
with $f,g\mathrel{:} K[X]$ and $g\ne0$, where $f/g=h/v$ means $fv=gh$.
Addition and multiplication use the usual numerator--denominator
formulas, and the inverse of a nonzero $f/g$ is $g/f$.

Throughout, $L$ denotes a rational-function field type
\[
                         L=K(X_1,\ldots,X_e),\qquad e\ge0,
\]
with the convention $K(X_1,\ldots,X_e)=K$ when $e=0$.
For further indeterminates $Y_1,\ldots,Y_\ell$, a polynomial
\[
 f\mathrel{:} L[Y_1,\ldots,Y_\ell]
\]
is specified by finitely many coefficients of type $L$.
We also call such an $f$ a \emph{polynomial over $L$}; here ``over $L$''
refers to the coefficients being of type $L$.
For polynomials $f,g$ over $L$, write $f\mid g$ if $g=fh$
for some polynomial $h$ in the same polynomial ring.

When $X$ denotes a single indeterminate over $L$, we define the derivative of
$f(X)=\sum_{j=0}^{d}c_jX^j\mathrel{:} L[X]$ by
$f'(X):=\sum_{j=1}^{d}jc_jX^{j-1}$.  The symbol $\gcd(f,g)$ denotes the
unique monic greatest common divisor when at least one input is
nonzero.  We set $\gcd(0,0):=0$.


\begin{definition}[Proper ideal type and approximate zero]\label{def:ideal-type}
Let
\[
 f_1,\ldots,f_m\mathrel{:} K[X_1,\ldots,X_n],
\]
and write
\[
 F=(f_1,\ldots,f_m),\qquad I=\langle f_1,\ldots,f_m\rangle.
\]
Here $I$ is an \emph{ideal type} specified by the finite generator datum
$F$.  For $g\mathrel{:} K[X]$, the assertion $g\mathrel{:} I$ means that there are
$h_1,\ldots,h_m\mathrel{:} K[X]$ such that
\[
                  g=h_1f_1+\cdots+h_mf_m.
\]
For another finitely generated ideal type $J=\langle g_1,\ldots,g_t\rangle$
in the same polynomial type, the relation $I\subseteq J$ means that
there is a finite polynomial matrix $(c_{ij})$ with
\[
                         f_i=\sum_{j=1}^{t}c_{ij}g_j
                         \qquad(1\le i\le m).
\]
Equality means such representations exist in both directions.
The ideal type $I$ is \emph{proper} if $\neg(1\mathrel{:}I)$, that is, if no
$h_1,\ldots,h_m\mathrel{:} K[X]$ satisfy
\[
                  1=h_1f_1+\cdots+h_mf_m.              \tag{2.1}\label{2.1}
\]
For $z\mathrel{:} K^n$, define
\[
 \mathcal N_F(z):=\sum_{j=1}^{m}\N(f_j(z)).             \tag{2.2}\label{2.2}
\]
If $\mathcal N_F(z)<\varepsilon^2$, then $z$ is called an
$\varepsilon$-approximate common zero of $F$.
\end{definition}

\begin{remark}[Ideal membership and properness]
Membership identities are checked coefficientwise.  Section~\ref{sec:groebner}
will also give finite tests for nonmembership: Theorem~\ref{thm:finiteGB}
constructs a monic Gr\"obner basis $G$ with generator representations,
and Theorem~\ref{thm:buchcrit} proves that the completely reduced remainder
$\operatorname{NF}_G(g)$ satisfies
\[
 g\mathrel{:} I\quad\Longleftrightarrow\quad\operatorname{NF}_G(g)=0.
\]
Thus properness is equivalent to $\operatorname{NF}_G(1)\ne0$.
Likewise, reducing the generators of $I$ by a Gr\"obner basis of $J$
decides $I\subseteq J$; zero remainders give the required generator
representations.  These tests also apply over $L$.
\end{remark}

\begin{theorem}[Finite approximate weak Nullstellensatz]\label{thm:main}
Let $m,n\mathrel{:}\mathbb N_{>0}$,
$f_1,\ldots,f_m\mathrel{:} K[X_1,\ldots,X_n]$, and
$\varepsilon\mathrel{:}\Q_{>0}$.  Then at least one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there exist polynomials $h_1,\ldots,h_m\mathrel{:} K[X_1,\ldots,X_n]$
      satisfying \eqref{2.1};
\item there exists a point $z\mathrel{:} K^n$ satisfying
      $\mathcal N_F(z)<\varepsilon^2$.
\end{enumerate}
In particular, if $I=\langle F\rangle$ is proper, then \textup{(ii)} holds.
\end{theorem}

\section{Elementary finite bounds}\label{sec:finite-bounds}

\begin{lemma}[Rational size inequalities]\label{lem:size}
For $u,v\mathrel{:} K$,
\[
 \N(u)\le \sig(u)^2,
 \qquad \sig(u+v)\le\sig(u)+\sig(v),
 \qquad \sig(uv)\le\sig(u)\sig(v).                    \tag{3.1}\label{3.1}
\]
For $b_{\rm bd}\mathrel{:}\Q_{\ge0}$ and a one variable polynomial
$f(X)=\sum_{j=0}^{d}c_jX^j\mathrel{:} K[X]$, define
\[
 \|f\|_{b_{\rm bd}}:=\sum_{j=0}^{d}\sig(c_j)b_{\rm bd}^j.                 \tag{3.2}\label{3.2}
\]
For $t\mathrel{:} K$ with $\sig(t)\le b_{\rm bd}$, one has
\[
 \sig(f(t))\le\|f\|_{b_{\rm bd}},
 \qquad \N(f(t))\le\|f\|_{b_{\rm bd}}^2.                         \tag{3.3}\label{3.3}
\]
For $z,w\mathrel{:} K$ with $\sig(z),\sig(w)\le b_{\rm bd}$ and an integer $j\ge1$,
\[
 \sig(z^j-w^j)\le jb_{\rm bd}^{j-1}\sig(z-w),                   \tag{3.4}\label{3.4}
\]
and
\[
 \sig(f(z)-f(w))
 \le \sig(z-w)\sum_{j=1}^{d}j\sig(c_j)b_{\rm bd}^{j-1}.         \tag{3.5}\label{3.5}
\]
\end{lemma}

\begin{proof}
See \cite[Lemmas~3.2--3.4]{FiniteFTA}.
\end{proof}

\begin{lemma}[Finite nonvanishing grid]\label{lem:grid}
Let $n,d\mathrel{:}\mathbb N$.
If
\[
 f\mathrel{:} K[X_1,\ldots,X_n],\qquad f\ne0,\qquad \deg f\le d,
\]
then there is some
\[
 a\in\{0,1,\ldots,d\}^n                              \tag{3.6}\label{3.6}
\]
satisfying $f(a)\ne0$.
\end{lemma}

\begin{proof}
For $n=0$, evaluation at the empty tuple leaves the nonzero constant
unchanged.
For $n=1$, if $f(0)=\cdots=f(d)=0$, repeated Euclidean division gives
\[
 X(X-1)\cdots(X-d)\mid f,
\]
contrary to $\deg f\le d$ and $f\ne0$.  For $n>1$, write
\[
 f=\sum_{j=0}^{d}f_j(X_1,\ldots,X_{n-1})X_n^j
\]
and choose $j_0$ such that $f_{j_0}\ne0$.  Since $\deg f_{j_0}\le d$, the induction
hypothesis gives
\[
 a'=(a_1,\ldots,a_{n-1})\in\{0,1,\ldots,d\}^{n-1}
 \qquad\text{with}\qquad f_{j_0}(a')\ne0.
\]
Consequently
\[
 g(X_n):=f(a',X_n)
       =\sum_{j=0}^{d}f_j(a')X_n^j
\]
is a nonzero polynomial of degree at most $d$.  By the one-variable case,
there exists $a_n\in\{0,1,\ldots,d\}$ such that
\[
                         f(a',a_n)=g(a_n)\ne0.
\]
Thus $a=(a',a_n)\in\{0,1,\ldots,d\}^n$ has the required property.
\end{proof}

\section{Polynomial reduction and Gr\"obner bases}\label{sec:groebner}

\subsection{Term orders and polynomial reduction}

\begin{definition}[Degree--lexicographic order]
\label{def:deglex}
Fix a variable order
\[
                         X_1\succ X_2\succ\cdots\succ X_n .
\]
For \(\alpha,\beta\mathrel{:}\mathbb N^n\), define
\[
 X^\alpha\prec_{\mathrm{dlex}}X^\beta
\]
if
\[
 |\alpha|<|\beta|,
\]
or if \(|\alpha|=|\beta|\) and, at the first coordinate \(k\) for which
\(\alpha_k\ne\beta_k\), one has \(\alpha_k<\beta_k\).
We write \(\prec\) for \(\prec_{\mathrm{dlex}}\), and
\(M\preceq N\) means \(M\prec N\) or \(M=N\).  Then
\[
 M\prec N\Longrightarrow UM\prec UN                       \tag{4.0}\label{4.0}
\]
for all monomials \(M,N,U\).  Moreover, for a monomial \(M\) with \(\deg M=d\),
\[
 \{N:N\preceq M\}
 \subseteq
 \{X^\alpha:|\alpha|\le d\},\qquad
 \#\{X^\alpha:|\alpha|\le d\}=\binom{d+n}{n}.             \tag{4.0a}\label{4.0a}
\]

The order $\prec$ is total, so every nonempty finite set of monomials has
a unique maximum.  
\end{definition}

\begin{definition}[Leading data]
For nonzero $p=\sum c_\alpha X^\alpha$, define its leading monomial by
\[
 \LM(p):=\max\{X^\alpha:c_\alpha\ne0\}.
\]
The leading coefficient $\LC(p)$ is the coefficient of $\LM(p)$ in $p$.
Define its leading term by
\[
 \LT(p):=\LC(p)\LM(p).
\]
The polynomial is monic if $\LC(p)=1$.
\end{definition}

\begin{definition}[Reduction]
If $p,g\ne0$ and $\LM(g)\mid\LM(p)$, one reduction step is
\[
 p\longmapsto
 p-\frac{\LC(p)}{\LC(g)}\frac{\LM(p)}{\LM(g)}g.         \tag{4.1}\label{4.1}
\]
Given an ordered finite tuple $G=(g_1,\ldots,g_s)$ of nonzero
polynomials (possibly the empty tuple), complete division starts
with
\[
 f_{\mathrm{cur}}:=p,\qquad r:=0,\qquad \mathfrak q_1=\cdots=\mathfrak q_s:=0
\]
and preserves
\[
                  p=\sum_{j=1}^{s}\mathfrak q_jg_j+f_{\mathrm{cur}}+r.          \tag{4.1a}\label{4.1a}
\]
If $\LT(f_{\mathrm{cur}})=cM$ and $g_j$ is the first reducer with
$\LM(g_j)\mid M$, define
\[
 U:=\frac{M}{\LM(g_j)},\qquad
 \lambda:=\frac{c}{\LC(g_j)},
\]
and update
\[
 f_{\mathrm{cur}}\leftarrow f_{\mathrm{cur}}-\lambda Ug_j,\qquad
 \mathfrak q_j\leftarrow \mathfrak q_j+\lambda U.                          \tag{4.1b}\label{4.1b}
\]
If no such reducer exists, update
\[
 f_{\mathrm{cur}}\leftarrow f_{\mathrm{cur}}-cM,\qquad r\leftarrow r+cM.             \tag{4.1c}\label{4.1c}
\]
Only a monomial satisfying
\[
                         \LM(g_j)\nmid M\quad(1\le j\le s)             \tag{4.1d}\label{4.1d}
\]
enters $r$.  Thus, when $f_{\mathrm{cur}}=0$, complete division records
\[
 p=\mathfrak q_1g_1+\cdots+\mathfrak q_sg_s+r,                              \tag{4.2}\label{4.2}
\]
where every monomial of $r$ satisfies \eqref{4.1d}.
\end{definition}

\begin{lemma}[Finite degree--lexicographic division]
\label{lem:deglex-division}
Let nonzero \(p\mathrel{:} L[X_1,\ldots,X_n]\) have total degree \(d\), and let \(G\) be any
finite reducer tuple.  Complete division \eqref{4.1a}--\eqref{4.1c} performs
at most
\[
                         \binom{d+n}{n}                  \tag{4.3}\label{4.3}
\]
steps.  Every monomial occurring in \(f_{\mathrm{cur}}\) or \(r\) during the division has
total degree at most \(d\).  For \(p=0\), division returns the zero
remainder without any steps.
\end{lemma}

\begin{proof}
Let \(M=\LM(f_{\mathrm{cur}})\).  In the reduction case \eqref{4.1b}, write
\[
                         g_j=\LC(g_j)\LM(g_j)
                              +\sum_{N\prec\LM(g_j)}c_NN.               \tag{4.4}\label{4.4}
\]
With \(U=M/\LM(g_j)\), equation \eqref{4.0} gives
\[
                         UN\prec U\LM(g_j)=M
                         \qquad(N\prec\LM(g_j)).          \tag{4.5}\label{4.5}
\]
Hence the term \(cM\) is cancelled and every newly created monomial is
strictly smaller than \(M\).  Since the order first compares total degree,
\[
                         UN\prec M\Longrightarrow
                         \deg(UN)\le\deg M.               \tag{4.6}\label{4.6}
\]
In the remainder case \eqref{4.1c}, \(M\) is removed from \(f_{\mathrm{cur}}\), no new
active monomial is created, and \(M\) is moved to \(r\).

Consequently the successive active leading monomials form a strictly
decreasing sequence, and every one has total degree at most \(d=\deg p\).
No leading monomial can occur twice.  Equation \eqref{4.0a} gives the bound
\eqref{4.3}.  The same argument gives the asserted degree bound for every
active and remainder monomial.
\end{proof}

\subsection{Critical pairs and the Gr\"obner property}

\begin{definition}[S-polynomials and their representations]
For monic $g_i,g_j$, define
\[
 \operatorname{lcm}(X^\alpha,X^\beta)
 :=X_1^{\max(\alpha_1,\beta_1)}\cdots
   X_n^{\max(\alpha_n,\beta_n)},
\]
\[
 M_{ij}:=\operatorname{lcm}(\LM(g_i),\LM(g_j)),
\]
\[
 S(g_i,g_j):=
 \frac{M_{ij}}{\LM(g_i)}g_i-
 \frac{M_{ij}}{\LM(g_j)}g_j.                           \tag{4.7}\label{4.7}
\]
For $G=(g_1,\ldots,g_s)$, consider representations
\[
 S(g_i,g_j)=\sum_{k=1}^{s}\mathfrak q_{ijk}g_k                    \tag{4.8}\label{4.8}
\]
for $i<j$, satisfying
\[
 \LM(\mathfrak q_{ijk}g_k)\prec M_{ij}
 \qquad\text{whenever }\mathfrak q_{ijk}g_k\ne0.                  \tag{4.8a}\label{4.8a}
\]
\end{definition}

\begin{theorem}[Finite Buchberger criterion]\label{thm:buchcrit}
Assume every S-polynomial of a monic finite tuple $G$ admits a representation
\eqref{4.8} with the leading monomial bound \eqref{4.8a}.  If a nonzero polynomial
$p$ has a representation
\[
                       p=\sum_{j=1}^{s}h_jg_j,           \tag{4.9}\label{4.9}
\]
then some $\LM(g_j)$ divides $\LM(p)$.
Complete division by $G$ gives a unique completely reduced remainder,
which is zero exactly when the dividend is of ideal type $\langle G\rangle$.
\end{theorem}

\begin{proof}
Let
\[
 M:=\max_{j:h_j\ne0}\LM(h_jg_j),\qquad
 \mathcal A:=\{j:1\le j\le s,\ h_j\ne0,\ \LM(h_jg_j)=M\}.
\]
If $M=\LM(p)$, divisibility is immediate.  Suppose $M\succ\LM(p)$.  Note
that the leading term of $h_j$ is $c_jM/\LM(g_j)$ for $j\in\mathcal A$,
where $c_j=\LC(h_j)$.
Cancellation of
the coefficient of $M$ gives
\[
                         \sum_{j\in\mathcal A}c_j=0.     \tag{4.10}\label{4.10}
\]
Fix $j_0\in\mathcal A$.  Direct expansion using \eqref{4.10} gives
\[
 \sum_{j\in\mathcal A}c_j\frac{M}{\LM(g_j)}g_j
 =\sum_{j\in\mathcal A\setminus\{j_0\}}
 c_j\frac{M}{M_{jj_0}}S(g_j,g_{j_0}).                  \tag{4.11}\label{4.11}
\]
Use $S(g_j,g_i)=-S(g_i,g_j)$ when the indices are reversed, and insert
the representations \eqref{4.8}.  Every resulting product has leading monomial strictly
smaller than $M$.  Tails of the $h_j$ also produce only smaller product
monomials.  Thus \eqref{4.9} is replaced by a finite identity with a strictly
smaller maximum product monomial.

Let \(M_0\) be the maximum product monomial in the original identity
\eqref{4.9}.  Each use of \eqref{4.11} strictly decreases that maximum.
Therefore every later maximum belongs to
\[
                         \{N:N\preceq M_0\}.             \tag{4.11b}\label{4.11b}
\]
This set is finite by \eqref{4.0a}; more precisely, it has at most
\[
                         \binom{\deg M_0+n}{n}
\]
elements.  Hence after finitely many replacements one reaches
\(M=\LM(p)\), proving divisibility.  If the dividend is of ideal type
$\langle G\rangle$, its remainder in \eqref{4.2} is also of that type;
a nonzero remainder would contradict divisibility.  Conversely, a zero
remainder gives the required generator representation.
For uniqueness, the difference of two completely reduced remainders of
the same dividend is of ideal type $\langle G\rangle$ and has only
standard monomials.  Divisibility therefore forces this difference to
be zero.
\end{proof}

\begin{definition}[Gr\"obner basis and leading-monomial ideal type]
A monic finite tuple $G$ is a
\emph{Gr\"obner basis} of $\langle G\rangle$ if every nonzero element
$p\mathrel{:}\langle G\rangle$ has $\LM(g)\mid\LM(p)$ for some $g\in G$.
The associated \emph{leading-monomial ideal type} is specified by
\[
 \operatorname{in}(G):=\langle\LM(g_1),\ldots,\LM(g_s)\rangle
.                \tag{4.11a}\label{4.11a}
\]
\end{definition}

\begin{definition}[Standard monomial]
Let $J$ be an ideal type in $L[Y_1,\ldots,Y_n]$ with a monic Gr\"obner basis
$G=(g_1,\ldots,g_t)$.  A monomial is \emph{standard for $G$} if it is not
divisible by any $\LM(g_\kappa)$.
\end{definition}

\begin{lemma}[Monomial membership and reduced remainders]
\label{lem:monomial-membership}
For monomials $M,M_1,\ldots,M_s$,
\[
 M\mathrel{:}\langle M_1,\ldots,M_s\rangle
 \quad\Longleftrightarrow\quad
 M_j\mid M\text{ for some }j.                          \tag{4.11c}\label{4.11c}
\]
If a nonzero polynomial $r$ is completely reduced by a monic tuple
$G=(g_1,\ldots,g_s)$, then
\[
 \LM(g_j)\nmid\LM(r)\qquad(1\le j\le s).               \tag{4.11d}\label{4.11d}
\]
\end{lemma}

\begin{proof}
If $M_j\mid M$, membership is immediate.  Conversely, suppose
\[
                         M=\sum_{j=1}^{s}h_jM_j.
\]
The coefficient of $M$ on the left is nonzero.  Hence some product $h_jM_j$
contains the monomial $M$, and then $M_j\mid M$.  This proves
\eqref{4.11c}.  Complete reduction gives
\(\LM(g_j)\nmid\LM(r)\) for each of the finitely many indices $j$,
which is \eqref{4.11d}.  By \eqref{4.11c}, these divisibility tests also
show that $\LM(r)$ has no representation in the monomial ideal type
generated by $\LM(g_1),\ldots,\LM(g_s)$.
\end{proof}

\subsection{Finite bounds for the Gr\"obner construction}

\begin{definition}[Step-controlled divisibility-avoiding sequence]
\label{def:step-controlled}
Let
\[
                         \delta:\mathbb N\longrightarrow\mathbb N
\]
be a nondecreasing rule computing $\delta(q)$ from a supplied
nonnegative integer $q$ by finitely many operations.  For
\(a=(a_1,\ldots,a_n)\mathrel{:}\mathbb N^n\), define
\[
 |a|:=a_1+\cdots+a_n,\qquad
 a\le b\Longleftrightarrow a_j\le b_j\quad(1\le j\le n).
\]
A finite sequence
\[
                         a^{(0)},a^{(1)},\ldots,a^{(\ell-1)}
                         \mathrel{:}\mathbb N^n
\]
is \(\delta\)-controlled if
\[
                         |a^{(q)}|\le\delta(q)
                         \quad(0\le q<\ell),             \tag{4.12}\label{4.12}
\]
and is divisibility-avoiding if
\[
                         a^{(i)}\nleq a^{(q)}
                         \quad(0\le i<q<\ell).           \tag{4.13}\label{4.13}
\]
\end{definition}

\begin{lemma}[Stepwise Buchberger degree control]
\label{lem:buch-degree}
Let the nonzero initial polynomials have total degree at most \(d\), and let
\[
                         d_0:=\max(1,d).                 \tag{4.14}\label{4.14}
\]
Let \(g^{(0)},\ldots,g^{(\ell-1)}\) be successively adjoined monic nonzero
remainders of S-polynomials under complete division by the polynomials
already present.  For \(0\le q<\ell\), before adjoining \(g^{(q)}\), every
polynomial present has degree at most
\[
                         2^qd_0.                        \tag{4.14a}\label{4.14a}
\]
Writing \(\LM(g^{(q)})=X^{a^{(q)}}\), we have
\[
 |a^{(q)}|\le\delta(q),\qquad
 \delta(q):=2^{q+1}d_0.                                \tag{4.14b}\label{4.14b}
\]
\end{lemma}

\begin{proof}
The bound \eqref{4.14a} holds at \(q=0\).  If it holds at \(q\), then,
for \(M_{ij}=\operatorname{lcm}(\LM(g_i),\LM(g_j))\) and
\(S(g_i,g_j)\ne0\),
\[
 \deg S(g_i,g_j)\le\deg M_{ij}
 \le\deg\LM(g_i)+\deg\LM(g_j)
 \le2^{q+1}d_0.                                        \tag{4.14c}\label{4.14c}
\]
Here \(\deg g=\deg\LM(g)\) because the order is degree--lexicographic.
By Lemma~\ref{lem:deglex-division}, division does not increase degree.
Hence \(\deg g^{(q)}\le2^{q+1}d_0\), proving both \eqref{4.14b} and the
induction step for \eqref{4.14a}.
\end{proof}

\begin{definition}[Counter sequences]
\label{def:counter-runs}
Fix a nondecreasing rule \(\delta:\mathbb N\to\mathbb N\) of the
kind just specified.  For \(k\mathrel{:}\mathbb N\), a
\emph{\(k\)-counter state} is a tuple
\[
 \mathcal C=(c_k,\ldots,c_0;q),\qquad c_k,\ldots,c_0,q\mathrel{:}\mathbb N.
                                                        \tag{4.15a}\label{4.15a}
\]
Write \(\mathbf c=(c_k,\ldots,c_0)\), and let
\(\mathbf e_i\mathrel{:}\mathbb N^{k+1}\) be defined by
\[
 (\mathbf e_i)_j:=
 \begin{cases}1,&j=i,\\0,&j\ne i,\end{cases}
 \qquad 0\le i,j\le k.
\]
Define the relation \(\longrightarrow_{\delta,k}\) by
\[
 (\mathbf c;q)
 \longrightarrow_{\delta,k}
 (\mathbf c-\mathbf e_0;q+1)
 \qquad(c_0>0),                                         \tag{4.15b}\label{4.15b}
\]
and, for \(1\le i\le k\), \(c_i>0\), and
\(h_{\rm ctr}\in\{0,\ldots,\delta(q)\}\), by
\[
 (\mathbf c;q)
 \longrightarrow_{\delta,k}
 (\mathbf c-\mathbf e_i+h_{\rm ctr}\mathbf e_{i-1};q+1).
                                                        \tag{4.15c}\label{4.15c}
\]
A \emph{\(k\)-counter sequence} is a finite sequence
\[
 \sigma=(\mathcal C^{(0)},\ldots,\mathcal C^{(t)}),\qquad
 \mathcal C^{(u)}\longrightarrow_{\delta,k}\mathcal C^{(u+1)}
 \quad(0\le u<t).
\]
Its length and terminal state are defined by
\[
 \ell(\sigma):=t,\qquad \operatorname{end}(\sigma):=\mathcal C^{(t)}.
\]
\end{definition}

\begin{definition}[Recursive bounds]
We define a family of functions
\[
 \gamma_{\delta,k}:\mathbb N^{k+1}\times\mathbb N\longrightarrow\mathbb N
 \qquad(k\ge0)
\]
by induction on \(k\).
For \(k=0\), set
\[
 \gamma_{\delta,0}(c_0;q):=c_0.                          \tag{4.15d}\label{4.15d}
\]
For \(k\ge1\), assume that \(\gamma_{\delta,k-1}\) has been defined.
Write \(\mathbf c=(c_{k-1},\ldots,c_0)\) and \(m=c_k\), and use the abbreviations
\[
\begin{aligned}
 \gamma_{\delta,k-1}(\mathbf c;q)
 &:=\gamma_{\delta,k-1}(c_{k-1},\ldots,c_0;q),\\
 \gamma_{\delta,k}(m,\mathbf c;q)
 &:=\gamma_{\delta,k}(m,c_{k-1},\ldots,c_0;q).
\end{aligned}
\]
We define \(\gamma_{\delta,k}(m,\mathbf c;q)\) by recursion on \(m\),
for all \(\mathbf c\mathrel{:}\mathbb N^k\) and \(q\mathrel{:}\mathbb N\).
Let \(\gamma_*:=\gamma_{\delta,k-1}(\mathbf c;q)\), and let
\(\mathcal P_{\delta,k-1}(\mathbf c;q)\) denote the finite list of
\((k-1)\)-counter sequences with initial state \((\mathbf c;q)\) and
length at most \(\gamma_*\), generated by the finite transition choices.
For \(\sigma\in\mathcal P_{\delta,k-1}(\mathbf c;q)\), let
\[
 \ell_\sigma:=\ell(\sigma),\qquad
 (\mathbf b_\sigma;s_\sigma):=\operatorname{end}(\sigma),\qquad
 s_\sigma=q+\ell_\sigma.                               \tag{4.15e}\label{4.15e}
\]
Here \(\mathbf b_\sigma=(b_{k-1,\sigma},\ldots,b_{0,\sigma})\mathrel{:}\mathbb N^k\).
With \(\mathbf e_{k-1}:=(1,0,\ldots,0)\mathrel{:}\mathbb N^k\), define
\[
 \gamma_{\delta,k}(0,\mathbf c;q):=\gamma_*,
\]
and, for \(m\ge1\),
\[
\begin{aligned}
 \gamma_{\delta,k}(m,\mathbf c;q)
 :=\max\Biggl\{&\gamma_*,\\
 &\max_{\substack{\sigma\in\mathcal P_{\delta,k-1}(\mathbf c;q)\\
                  0\le h_{\rm ctr}\le\delta(s_\sigma)}}
 \Bigl[
 \ell_\sigma+1+
 \gamma_{\delta,k}
 (m-1,\mathbf b_\sigma+h_{\rm ctr}\mathbf e_{k-1};s_\sigma+1)
 \Bigr]\Biggr\}.
\end{aligned}                                          \tag{4.15f}\label{4.15f}
\]
\end{definition}

\begin{remark}
The family \(\mathcal P_{\delta,k-1}(\mathbf c;q)\) contains the
length-zero sequence \(((\mathbf c;q))\) and need not consist of maximal
sequences.  Its defining length bound gives
\[
 \#\mathcal P_{\delta,k-1}(\mathbf c;q)
 \le\sum_{t=0}^{\gamma_*}
 \bigl[1+(k-1)(\delta(q+\gamma_*)+1)\bigr]^t:
\]
at each stage there is at most one choice in \eqref{4.15b}, and at most
\(\delta(q+\gamma_*)+1\) choices for each of the \(k-1\) indices in
\eqref{4.15c}.  Thus the recursion uses only bounded finite families.
\end{remark}

\begin{lemma}[Recursive finite stopping bound]
\label{lem:gamma-finite}
The integer \(\gamma_{\delta,k}(c_k,\ldots,c_0;q)\) is computable by a finite
procedure.  Every \(k\)-counter sequence \(\tau\) with initial state
\((c_k,\ldots,c_0;q)\) satisfies
\[
 \ell(\tau)\le\gamma_{\delta,k}(c_k,\ldots,c_0;q).
\]
\end{lemma}

\begin{proof}
Induct on \(k\), and then on \(m:=c_k\).  For \(k=0\), each relation
\eqref{4.15b} decreases \(c_0\) by one, so \(\ell(\tau)\le c_0\).
For \(k\ge1\), write the initial state as \((m,\mathbf c;q)\) and let
\(\gamma_*:=\gamma_{\delta,k-1}(\mathbf c;q)\).  By the induction hypothesis
on \(k\), every \((k-1)\)-counter sequence with the indicated initial
state has length at most \(\gamma_*\), so it occurs in the explicitly
bounded list \(\mathcal P_{\delta,k-1}(\mathbf c;q)\).  The counting bound
above makes this list finite.  Each recursive call either decreases \(k\), or leaves \(k\)
unchanged and decreases \(m\).  Hence the recursion terminates.

If the first coordinate remains
constant throughout \(\tau\), deleting that coordinate gives a
\((k-1)\)-counter sequence, so \(\ell(\tau)\le\gamma_*\).
Otherwise, let \(t\) be the index of the first relation that decreases
this coordinate.  The preceding \(t\) relations, with the constant first
coordinate deleted, form a sequence
\(\sigma\in\mathcal P_{\delta,k-1}(\mathbf c;q)\).  The next state is
\[
 (m-1,\mathbf b_\sigma+h_{\rm ctr}\mathbf e_{k-1};s_\sigma+1),
 \qquad 0\le h_{\rm ctr}\le\delta(s_\sigma).
\]
The induction hypothesis on \(m\) gives
\[
 \ell(\tau)\le\ell_\sigma+1+
 \gamma_{\delta,k}(m-1,\mathbf b_\sigma+h_{\rm ctr}\mathbf e_{k-1};s_\sigma+1)
 \le\gamma_{\delta,k}(m,\mathbf c;q).
\]
\end{proof}

\begin{lemma}[Finite Dickson bound]\label{lem:dickson}
Every \(\delta\)-controlled divisibility-avoiding sequence in \(\mathbb N^n\)
has length at most the computable integer
\[
 R_{\delta,n}
 :=\gamma_{\delta,n}(1,0,\ldots,0;0).                  \tag{4.16}\label{4.16}
\]
\end{lemma}

\begin{proof}
Let \(a^{(0)},\ldots,a^{(\ell-1)}\) satisfy \eqref{4.12}--\eqref{4.13},
and write \([n]:=\{1,\ldots,n\}\).  For \(\mathcal J\subseteq[n]\)
and \(b\mathrel{:}\mathbb N^n\), define the coordinate slice \(\mathcal S(\mathcal J,b)\) by
\[
 a\mathrel{:} \mathcal S(\mathcal J,b)\quad\Longleftrightarrow\quad
 (a\mathrel{:}\mathbb N^n)\ \land\!
 \bigwedge_{j\in[n]\setminus \mathcal J}(a_j=b_j),
 \qquad \dim \mathcal S(\mathcal J,b):=|\mathcal J|.
\]
If
\(a^{(q)}\mathrel{:} \mathcal S(\mathcal J,b)\), then, for every \(a\mathrel{:}\mathbb N^n\),
\[
 \bigl(a\mathrel{:} \mathcal S(\mathcal J,b)\ \land\ \neg(a^{(q)}\le a)\bigr)
 \quad\Longleftrightarrow\quad
 \bigvee_{j\in \mathcal J}\ \bigvee_{0\le t<a_j^{(q)}}
 \bigl(a\mathrel{:} \mathcal S(\mathcal J,b)\ \land\ a_j=t\bigr).
\]
An empty conjunction is true and an empty disjunction is false.

Construct indexed lists of coordinate slices
\[
 \mathcal F_q=(\mathcal S_\lambda^{(q)})_{\lambda=1}^{m_q}
 \qquad(0\le q\le\ell)
\]
with the covering property
\[
 \bigvee_{\lambda=1}^{m_q}\bigl(a^{(k)}\mathrel{:} \mathcal S_\lambda^{(q)}\bigr)
 \qquad(q\le k<\ell).
\]
Let \(\mathcal F_0=(\mathcal S([n],0))\), where \(\mathcal S([n],0)=\mathbb N^n\).
For \(q<\ell\), let \(\lambda_q\) be the least index such that
\(a^{(q)}\mathrel{:} \mathcal S_{\lambda_q}^{(q)}\), and write
\(\mathcal S_{\lambda_q}^{(q)}=\mathcal S(\mathcal J_q,b_q)\).
List the finitely many pairs
\[
 \mathcal A_q:=\{(j,t):j\in \mathcal J_q,\ 0\le t<a_j^{(q)}\}.
\]
For such a pair, let \(b_q^{j,t}\) be \(b_q\) with its \(j\)-th entry
replaced by \(t\), and define the slice
\[
 \mathcal S_{q;j,t}:=\mathcal S(\mathcal J_q\setminus\{j\},b_q^{j,t}).
\]
Define
\[
 \mathcal F_{q+1}
 :=(\mathcal S_\lambda^{(q)})_{\substack{1\le\lambda\le m_q\\\lambda\ne\lambda_q}}
 \sqcup(\mathcal S_{q;j,t})_{(j,t)\in\mathcal A_q},
\]
where \(\sqcup\) denotes concatenation of finite lists, with the second
list ordered lexicographically by \((j,t)\).
We verify the covering property for \(\mathcal F_{q+1}\).
Fix \(k\) with \(q<k<\ell\).  By the covering property of
\(\mathcal F_q\), the point \(a^{(k)}\) belongs to at least one
slice of that list.  If it belongs to a slice with index different
from \(\lambda_q\), that slice is retained in \(\mathcal F_{q+1}\).
It therefore suffices to consider the case
\(a^{(k)}\mathrel{:}\mathcal S(\mathcal J_q,b_q)\).
Since \(a^{(q)}\) also belongs to this slice, its fixed coordinates give
\[
 a_j^{(k)}=(b_q)_j=a_j^{(q)}
 \qquad(j\in[n]\setminus\mathcal J_q).
\]
On the other hand, \eqref{4.13} gives
\(a^{(q)}\nleq a^{(k)}\), so some coordinate satisfies
\(a_j^{(k)}<a_j^{(q)}\).  This strict inequality cannot hold at a fixed coordinate, so
\(j\in\mathcal J_q\).  Set \(t:=a_j^{(k)}\); then
\[
 (j,t)\in\mathcal A_q,\qquad
 a^{(k)}\mathrel{:}\mathcal S(\mathcal J_q\setminus\{j\},b_q^{j,t})
 =\mathcal S_{q;j,t}.
\]
Indeed, the old fixed coordinates still agree with \(b_q\), and
the newly fixed coordinate is \(a_j^{(k)}=t\).  Thus every point
with \(q<k<\ell\) is covered by \(\mathcal F_{q+1}\).
If \(\mathcal J_q=\varnothing\), the removed slice is the singleton
\(\{a^{(q)}\}\); it contains no later point, by \eqref{4.13},
so no replacement slice is needed.

Define
\[
 c_k(q):=\#\{\lambda:1\le\lambda\le m_q,\quad
                    \dim \mathcal S_\lambda^{(q)}=k\}
 \quad(0\le k\le n),
 \qquad \mathbf c(q):=(c_n(q),\ldots,c_0(q)).
\]
Then \(\mathbf c(0)=(1,0,\ldots,0)\).  At the \(q\)-th replacement, let
\(k:=|\mathcal J_q|\) and
\[
 h_q:=\#\mathcal A_q=\sum_{j\in \mathcal J_q}a_j^{(q)}
 \le|a^{(q)}|\le\delta(q).                            \tag{4.16a}\label{4.16a}
\]
One \(k\)-dimensional slice is removed; if \(k>0\), exactly \(h_q\)
slices of dimension \(k-1\) are added.  If \(k=0\), the family
\(\mathcal A_q\) is empty.  Thus
\[
 \mathbf c(q+1)=
 \begin{cases}
 \mathbf c(q)-\mathbf e_0,&k=0,\\
 \mathbf c(q)-\mathbf e_k+h_q\mathbf e_{k-1},&k>0.
 \end{cases}
\]
Since \(c_k(q)>0\) and \(0\le h_q\le\delta(q)\),
\[
 (\mathbf c(q);q)\longrightarrow_{\delta,n}
 (\mathbf c(q+1);q+1).
\]
Thus
\[
 ((\mathbf c(0);0),\ldots,(\mathbf c(\ell);\ell))
\]
is an \(n\)-counter sequence of length \(\ell\) with initial state
\((1,0,\ldots,0;0)\).  By Lemma~\ref{lem:gamma-finite},
\[
 \ell\le\gamma_{\delta,n}(1,0,\ldots,0;0)=R_{\delta,n}.
\]
\end{proof}

\begin{theorem}[Finite Gr\"obner basis construction]
\label{thm:finiteGB}
Let
\[
 F=(f_1,\ldots,f_m)^{\mathsf t},\qquad
 f_j\mathrel{:} L[X_1,\ldots,X_n].
\]
A finite procedure produces a monic Gr\"obner basis \(G\) of \(\langle F\rangle\),
representations \eqref{4.8} with the leading monomial bound \eqref{4.8a}, and
polynomial matrices \(\mathsf A,\mathsf B\) satisfying
\[
 G=\mathsf A F,\qquad F=\mathsf B G.                                     \tag{4.17}\label{4.17}
\]
It decides whether \(1\mathrel{:}\langle F\rangle\) and, in that case, produces an identity
\(1=\sum_jh_jf_j\).
\end{theorem}

\begin{proof}
Start with the monic normalizations of the nonzero entries of \(F\).
Successively reduce each unexamined S-polynomial by the current tuple,
adjoining the monic normalization of every nonzero remainder and retaining
the expressions in terms of \(F\).
Let \(s_0\) be the number of nonzero entries of \(F\), and let \(d\) be
their maximum degree, with \(d=0\) if \(s_0=0\).  Let
\[
 d_0:=\max(1,d),\qquad \delta(q):=2^{q+1}d_0,\qquad
 R:=R_{\delta,n},
\]
and
\[
 n_{\rm row}:=s_0+R,\qquad
 n_{\rm pair}:=\binom{n_{\rm row}}2.                   \tag{4.18}\label{4.18}
\]
These bounds depend only on the initial data.

For the successively adjoined polynomials \(g^{(q)}\), write
\(\LM(g^{(q)})=X^{a^{(q)}}\).  Lemma~\ref{lem:buch-degree} and complete
reduction give
\[
 |a^{(q)}|\le\delta(q),\qquad
 a^{(i)}\nleq a^{(q)}\quad(i<q).
\]
Lemma~\ref{lem:dickson} therefore bounds the number of additions by \(R\).
There are at most \(n_{\rm row}\) polynomials and \(n_{\rm pair}\) distinct
pairs.  Each pair is examined once, and every division is finite by
Lemma~\ref{lem:deglex-division}; hence this construction terminates.
Moreover, Lemma~\ref{lem:monomial-membership} gives at every addition
\[
 \LM(g)\nmid\LM(g^{(q)})\qquad(g\text{ an entry of }G_{\rm old}).
                                                        \tag{4.19}\label{4.19}
\]

If a nonzero remainder \(r\) is obtained from a pair, its division identity
is \(S(g_i,g_j)=\sum_\kappa \mathfrak q_\kappa g_\kappa+r\).  Every nonzero product on the
right, including \(r\), has leading monomial strictly smaller than
\(M_{ij}\).  Replacing \(r\) by its scalar multiple of the newly adjoined
monic polynomial gives \eqref{4.8}.  Thus every examined pair admits such a
representation, which remains valid after further additions.
Theorem~\ref{thm:buchcrit} shows that the final \(G\) is a Gr\"obner basis.

Every adjoined polynomial is a combination of earlier polynomials;
retaining these identities gives \(G=\mathsf A F\).  The normalized nonzero entries
of \(F\) remain in \(G\), giving \(F=\mathsf B G\).
Finally, \(1\mathrel{:}\langle F\rangle=\langle G\rangle\) if and only if some \(\LM(g)\) divides \(1\),
by Theorem~\ref{thm:buchcrit}.  This is equivalent to the occurrence of a
constant polynomial in \(G\); its monic normalization and its expression
in \(F\) give the required identity.
\end{proof}

\subsection{Homogenization and elimination}

\begin{definition}[Homogenization]
\label{def:homogenization}
Let nonzero \(p(X)=\sum_\alpha c_\alpha X^\alpha\) have total degree \(d\).
With a new variable \(X_0\), define
\[
 p^{\mathrm h}(X_0,X)
 :=X_0^dp(X_1/X_0,\ldots,X_n/X_0)
 =\sum_\alpha c_\alpha X_0^{d-|\alpha|}X^\alpha.       \tag{4.20}\label{4.20}
\]
Every monomial of \(p^{\mathrm h}\) has total degree \(d\), and
\[
                         p^{\mathrm h}(1,X)=p(X).        \tag{4.20a}\label{4.20a}
\]
Define \(0^{\mathrm h}:=0\).
\end{definition}

\begin{lemma}[Homogeneous degree--lexicographic elimination]
\label{lem:elim}
Let \(F=(f_1,\ldots,f_m)\subset K[S,Y]\), let
\[
                         \widetilde F:=
 (f_1^{\mathrm h},\ldots,f_m^{\mathrm h})
 \subset K[X_0,S,Y],                                    \tag{4.21}\label{4.21}
\]
and order the variables
\[
                         Y_1\succ\cdots\succ Y_v
 \succ X_0\succ S_1\succ\cdots\succ S_e                \tag{4.22}\label{4.22}
\]
in degree--lexicographic order.  If \(G\) is the Gr\"obner basis of
\(\langle\widetilde F\rangle\) supplied by Theorem~\ref{thm:finiteGB}, then every
\(g\in G\) is homogeneous and
\[
 \bigl[\forall p\mathrel{:} K[S],\ ((p\mathrel{:}\langle F\rangle)\Rightarrow p=0)\bigr]
 \quad\Longleftrightarrow\quad
 \bigwedge_{g\in G}\neg\bigl(g\mathrel{:} K[X_0,S]\bigr).                            \tag{4.23}\label{4.23}
\]
If an entry $g$ of $G$
is of type $K[X_0,S]$, then
\[
                         g(1,S)\mathrel{:} K[S],\quad g(1,S)\ne0,\qquad g(1,S)\mathrel{:}\langle F\rangle.     \tag{4.24}\label{4.24}
\]
\end{lemma}

\begin{proof}
The generators \(f_j^{\mathrm h}\) are homogeneous.  If \(g_i,g_j\) are
homogeneous, both summands of \(S(g_i,g_j)\) have total degree
\[
                         \deg\operatorname{lcm}
                         (\LM(g_i),\LM(g_j)).
\]
In division of a homogeneous polynomial, \eqref{4.4}--\eqref{4.6} show that
each subtraction and every remainder term has that same total degree.
Induction over the pair queue therefore proves that every element of \(G\) is
homogeneous.

Suppose first that an entry $g$ of $G$ is of type $K[X_0,S]$.  Write its homogeneous
expansion as
\[
                         g=\sum_{\alpha,i}
                         c_{\alpha i}X_0^i S^\alpha,
 \qquad |\alpha|+i=d.                                   \tag{4.25}\label{4.25}
\]
For each $\alpha$, homogeneity fixes $i=d-|\alpha|$; hence setting
$X_0=1$ cannot cancel distinct terms, and $g(1,S)\ne0$.  From the identity
\[
                         g=\sum_{j=1}^{m}a_j(X_0,S,Y)f_j^{\mathrm h}
\]
one obtains
\[
                         g(1,S)=
 \sum_{j=1}^{m}a_j(1,S,Y)f_j(S,Y),       \tag{4.26}\label{4.26}
\]
proving one implication of \eqref{4.23} and \eqref{4.24}.

Conversely, let a supplied nonzero $p\mathrel{:} K[S]$ have a representation
\[
                         p(S)=\sum_{j=1}^{m}
                         h_j(S,Y)f_j(S,Y).               \tag{4.27}\label{4.27}
\]
Define
\[
 d:=\max\!\left(
 \deg p,\ 
 \max_{j:h_jf_j\ne0}(\deg h_j+\deg f_j)\right).          \tag{4.28}\label{4.28}
\]
Homogenizing every summand to the common degree \(d\) gives the finite
identity
\[
 X_0^{d-\deg p}p^{\mathrm h}(X_0,S)
 =
 \sum_{j:h_jf_j\ne0}
 X_0^{d-\deg h_j-\deg f_j}
 h_j^{\mathrm h}(X_0,S,Y)f_j^{\mathrm h}(X_0,S,Y).      \tag{4.29}\label{4.29}
\]
The left side is a nonzero polynomial of type $K[X_0,S]$ with a
representation in terms of $\widetilde F$.  Theorem~\ref{thm:buchcrit} supplies
\(g\in G\) such that
\[
                         \LM(g)\mid
 \LM\!\left(X_0^{d-\deg p}p^{\mathrm h}\right).          \tag{4.30}\label{4.30}
\]
Thus \(\LM(g)\) contains no \(Y\)-variable.  If another monomial of \(g\)
contained a \(Y\)-variable, then it would have the same total degree as
\(\LM(g)\), and the variable order \eqref{4.22} would make it larger than
\(\LM(g)\).  This is impossible.  Hence \(g\mathrel{:} K[X_0,S]\), proving the other
implication of \eqref{4.23}.
\end{proof}

\section{From a proper ideal to a finite quotient algebra}\label{sec:finite-quotient}

We construct finite coordinate algebras and their quotients, then obtain
the required quotient data from a proper polynomial ideal type.

\begin{definition}[Finite algebra type]\label{def:finite-algebra}
A \emph{finite $L$-algebra type} $A$ is specified by a finite coordinate
basis $(e_1,\ldots,e_s)$, the coordinates of a unit $1$, and a multiplication table
\[
                         e_ie_j=\sum_{k=1}^{s}c_{ij}^{\,k}e_k.
\]
An object $x\mathrel{:} A$ is a tuple $(x_1,\ldots,x_s)\mathrel{:} L^s$, written
$x=\sum_i x_ie_i$.  Addition is coordinatewise; multiplication uses
the table.  The data must satisfy the unit, commutativity, and associativity
identities, checked on the basis.  Here \emph{finite} means finite-dimensional
with these data supplied.
\end{definition}

\begin{remark}[Kernels and images in coordinates]\label{rem:finite-linear-types}
For a finite matrix $\mathsf C$ over $L$, $\ker \mathsf C$ denotes the solution type
of $\mathsf C v=0$.  Row reduction gives an independent list $(n_1,\ldots,n_{\ell_{\rm ker}})$
expressing each solution as $v=\sum_j t_jn_j$ with unique coefficients.
The image is represented by a column basis of $\mathsf C$; row reduction
tests membership and computes coordinates.
\end{remark}

\begin{proposition}[Quotients of finite coordinate algebras]
\label{prop:coordinate-quotient}
Let $A$ be a finite $K$-algebra type with basis $(e_1,\ldots,e_s)$.
Suppose independent vectors $(n_1,\ldots,n_{\ell_{\rm id}})$ are supplied, together
with expressions of each $e_i n_j$ as a $K$-linear combination of
the $n_k$.  These data specify an ideal type
$\mathfrak n=\langle n_1,\ldots,n_{\ell_{\rm id}}\rangle_A$ and a finite quotient-algebra
type $A/\mathfrak n$ of dimension $s-\ell_{\rm id}$.
\end{proposition}

\begin{proof}
For a supplied $x\mathrel{:} A$, membership in $\mathfrak n$ means an identity
$x=\sum_j a_jn_j$ with $a_j\mathrel{:} A$.  The supplied multiplication
identities show that these are exactly the $K$-linear combinations
of the $n_j$; thus membership is decided by finite row reduction.
Extend $(n_1,\ldots,n_{\ell_{\rm id}})$ to a basis
$(n_1,\ldots,n_{\ell_{\rm id}},b_1,\ldots,b_{d_{\rm quot}})$ of $A$, where $d_{\rm quot}=s-\ell_{\rm id}$.
For $x\mathrel{:} A$, let $[x]_{\mathfrak n}$ be its last $d_{\rm quot}$ coordinates in this basis.
Define $A/\mathfrak n$ to be the type of these coordinate tuples, with
\[
 [x]_{\mathfrak n}+[y]_{\mathfrak n}=[x+y]_{\mathfrak n},\qquad [x]_{\mathfrak n}[y]_{\mathfrak n}=[xy]_{\mathfrak n}.
\]
Representatives have the same coordinates exactly when their difference
is of ideal type $\mathfrak n$.  Hence the operations are independent of
representatives and inherit the algebra identities of $A$.
The quotient basis is $([b_1]_{\mathfrak n},\ldots,[b_{d_{\rm quot}}]_{\mathfrak n})$, its unit is $[1]_{\mathfrak n}$,
and its multiplication table consists of the last $d_{\rm quot}$ coordinates of
the products $b_i b_j$.  Another complement gives an isomorphic algebra
by a finite change of basis.
\end{proof}

\begin{definition}[Zero-dimensional ideal data]
\label{def:finite-quotient-type}
Let $J=\langle F\rangle$ be an ideal type in $L[Y_1,\ldots,Y_\ell]$.
The finite data specifying that $J$ is \emph{zero-dimensional} are, for
each $k$, a monic polynomial
\[
 h_k(Y_k)=Y_k^{d_k}+\sum_{i=0}^{d_k-1}a_{ki}Y_k^i,\qquad d_k\ge0,
\]
together with a representation of $h_k$ in terms of $F$.
If $J$ is proper, necessarily $d_k\ge1$.
For $\ell=0$, the relation list is empty.

The next lemma constructs the quotient type from these data.
\end{definition}

\begin{lemma}[Standard-monomial quotient construction]\label{lem:standard-basis}
Let $J$ be an ideal type in $L[Y_1,\ldots,Y_\ell]$ with the data of
Definition~\ref{def:finite-quotient-type}.  Finite Gr\"obner division
constructs a finite $L$-algebra type, denoted by $L[Y]/J$, whose
coordinate basis is represented by the standard monomials.
It is nonzero if $J$ is proper.
\end{lemma}

\begin{proof}
Compute a monic Gr\"obner basis $G$ by Theorem~\ref{thm:finiteGB}.
Since each supplied $h_k$ is of ideal type $J$ with
$\LM(h_k)=Y_k^{d_k}$, some $\LM(g)$ divides this pure power.
Consequently every standard monomial $Y^\alpha$ satisfies
$0\le\alpha_k<d_k$.  Inspect this finite box and retain the monomials
not divisible by any $\LM(g)$, obtaining $(M_1,\ldots,M_s)$.
When $\ell=0$, the sole candidate is $1$, subject to the same test.

An object of the proposed quotient type is an $s$-tuple over $L$.
For a supplied $f\mathrel{:} L[Y]$, define $[f]_J$ as the coefficient tuple
of its completely reduced remainder in $(M_1,\ldots,M_s)$.
Theorem~\ref{thm:buchcrit} gives
\[
 [f]_J=[g]_J\quad\Longleftrightarrow\quad f-g\mathrel{:} J.
\]
Every tuple $(c_1,\ldots,c_s)$ is represented by
$\sum_i c_iM_i$, whose remainder is itself.  Thus the coordinate basis is
\[
                         ([M_1]_J,\ldots,[M_s]_J).
\]
Define addition and multiplication by
\[
 [f]_J+[g]_J=[f+g]_J,\qquad [f]_J[g]_J=[fg]_J.          \tag{5.0}\label{5.0}
\]
Changing representatives changes the sums and products by elements
of the ideal type $J$, so both operations are well-defined and
inherit the algebra identities from finite polynomial arithmetic.
The unit is $[1]_J$, and division of the $s^2$ products $M_iM_j$
gives the finite multiplication table required by
Definition~\ref{def:finite-algebra}.
Properness gives $[1]_J\ne0$.  We omit the subscript on $[f]_J$ when
the ideal is fixed.
\end{proof}

\begin{remark}[Finite-dimensional quotients]
Definition~\ref{def:finite-quotient-type} supplies finite-dimensionality
data before the quotient is used.  Conversely, a finite coordinate
presentation yields the required relations by linear dependence among
powers of each coordinate.  For proper ideals, this is the usual
zero-dimensional condition.  Finiteness refers to coordinate length,
not the number of values; the quotient need not be a field.
\end{remark}

\begin{definition}[Coordinate-independent set]
For a proper ideal type $I$ in $K[X_1,\ldots,X_n]$, a coordinate subset
$S\subseteq\{X_1,\ldots,X_n\}$ is independent modulo $I$ if the
following predicate holds:
\[
 \operatorname{Ind}_I(S)\quad:\Longleftrightarrow\quad
 \forall f\mathrel{:} K[S],\ ((f\mathrel{:} I)\Rightarrow f=0).                \tag{5.1}\label{5.1}
\]
\end{definition}

\begin{remark}[Elimination and coordinate selection]
Lemma~\ref{lem:elim} decides $\operatorname{Ind}_I(S)$ by
variable-occurrence tests on a homogeneous Gr\"obner basis.  If it fails,
the lemma gives a nonzero polynomial of type $K[S]$ and its generator
representation in $I$.  A maximal independent subset is chosen from
the $2^n$ coordinate subsets, ordered by their indicator tuples.
\end{remark}

\begin{theorem}[Finite proper zero-dimensional specialization]
\label{thm:specialize}
Let $I=\langle F\rangle$ be a proper ideal type in $K[X]$.
A finite procedure permutes the variables and writes them as
\[
 X=(S,Y),\qquad S=(S_1,\ldots,S_e),\quad
 Y=(Y_1,\ldots,Y_\ell),                                    \tag{5.2}\label{5.2}
\]
and produces a point $a\mathrel{:} K^e$ such that
\[
 J_a:=\langle f_1(a,Y),\ldots,f_m(a,Y)\rangle             \tag{5.3}\label{5.3}
\]
is proper and zero-dimensional.  It also produces a monic Gr\"obner basis
of $J_a$, the two matrices expressing this basis and the original
generators in terms of each other, and the specializations of \eqref{5.16}.
If $\ell=0$, then $I=0$.
\end{theorem}

\begin{proof}
Enumerate the $2^n$ coordinate subsets.  For every $S$, homogenize \(F\)
and apply the degree--lexicographic elimination test of
Lemma~\ref{lem:elim}; this decides
\[
                             \operatorname{Ind}_I(S).              \tag{5.4}\label{5.4}
\]
The empty coordinate list satisfies \eqref{5.4}: a supplied nonzero
constant of type $I$ could be inverted, giving $1\mathrel{:} I$.  Choose the first
inclusion-maximal $S$ satisfying \eqref{5.4}, and let $Y$ be its complement.

If $\ell=0$, then $S=X$ and \eqref{5.4} gives $I=0$.  Let
$a=(0,\ldots,0)$.  Then $J_a$ is the zero ideal type in $K$, with the empty Gr\"obner basis and zero
transformation matrices.  Hence assume $\ell>0$.

For $1\le k\le \ell$, maximality of $S$ gives
\[
 \neg\operatorname{Ind}_I(S\cup\{Y_k\}).                                  \tag{5.5}\label{5.5}
\]
Apply Lemma~\ref{lem:elim} with retained variables \((S,Y_k)\) and
eliminated variables \(Y\setminus\{Y_k\}\).  It supplies a first homogeneous
row
\[
 \widetilde h_k(X_0,S,Y_k)\mathrel{:} K[X_0,S,Y_k],\qquad
 \widetilde h_k\ne0,\qquad
 \widetilde h_k\mathrel{:}\langle\widetilde F\rangle.
\]
Dehomogenize its representation at \(X_0=1\).  Equation \eqref{4.24} gives
\[
 \begin{aligned}
 h_k(S,Y_k)
   &:=\widetilde h_k(1,S,Y_k)
     =\sum_{i=0}^{d_k}c_{ki}(S)Y_k^i\\
   &=\sum_{j=1}^{m}u_{kj}(S,Y)f_j(S,Y),\\
 c_{k,d_k}(S)&\ne0,\qquad d_k\ge1.
 \end{aligned}                                         \tag{5.6}\label{5.6}
\]
Indeed, $d_k=0$ would give a nonzero $h_k\mathrel{:} K[S]$ with
$h_k\mathrel{:} I$, contradicting \eqref{5.4}.

Let
\[
 L:=K(S),
 \qquad I_L:=\langle f_1,\ldots,f_m\rangle_{L[Y]}.                    \tag{5.7}\label{5.7}
\]
Division of \eqref{5.6} by $c_{k,d_k}(S)$ gives
\[
 \widehat h_k
 :=c_{k,d_k}(S)^{-1}h_k
 =Y_k^{d_k}+\sum_{i=0}^{d_k-1}a_{ki}(S)Y_k^i
 \mathrel{:} I_L.                                             \tag{5.8}\label{5.8}
\]
These are the finite dimensionality data required by
Definition~\ref{def:finite-quotient-type}.  In polynomial congruence notation,
\[
 Y_k^{d_k}\equiv-\sum_{i=0}^{d_k-1}a_{ki}(S)Y_k^i\pmod{I_L}.
                                                            \tag{5.9}\label{5.9}
\]
Induction on the exponent of $Y_k$, followed by induction on $k$, reduces
every monomial, modulo $I_L$, to an $L$-linear combination of elements of the finite set
\[
 \mathcal M:=
 \left\{Y_1^{\alpha_1}\cdots Y_\ell^{\alpha_\ell}:
        0\le\alpha_k<d_k\ (1\le k\le \ell)\right\},
 \qquad |\mathcal M|=\prod_{k=1}^{\ell}d_k.              \tag{5.10}\label{5.10}
\]
Thus, by Lemma~\ref{lem:standard-basis},
\[
                         A_{\rm loc}:=L[Y]/I_L          \tag{5.11}\label{5.11}
\]
is finite-dimensional over \(L\).

We prove that the ideal type $I_L$ is proper.  Suppose that
\[
                         1=\sum_{j=1}^{m}h_j(S,Y)f_j(S,Y),
 \qquad h_j\mathrel{:} L[Y].                                  \tag{5.12}\label{5.12}
\]
Write every coefficient occurring in the finite tuple $(h_1,\ldots,h_m)$ as
\[
                         \frac{u_{j\alpha}(S)}{v_{j\alpha}(S)},
 \qquad v_{j\alpha}(S)\ne0,
\]
and define
\[
 b(S):=\prod_{j,\alpha}v_{j\alpha}(S)\ne0,
 \qquad \widetilde h_j:=b h_j\mathrel{:} K[S,Y].              \tag{5.13}\label{5.13}
\]
Multiplication of \eqref{5.12} by $b$ gives
\[
                 0\ne b(S)=\sum_{j=1}^{m}\widetilde h_j(S,Y)f_j(S,Y)
                 \mathrel{:} I,                      \tag{5.14}\label{5.14}
\]
contrary to \eqref{5.4}.  Hence $I_L$ is proper and $A_{\rm loc}\ne0$.

Apply Theorem~\ref{thm:finiteGB} over $L$ to obtain a monic Gr\"obner basis
$G=(g_1,\ldots,g_t)$ with the identities
\[
 g_\kappa=\sum_{j=1}^{m}a_{\kappa j}(S,Y)f_j,
 \qquad
 f_j=\sum_{\kappa=1}^{t}b_{j\kappa}(S,Y)g_\kappa,              \tag{5.15}\label{5.15}
\]
and, for every $\iota<\kappa$, a representation
\[
 S(g_\iota,g_\kappa)=\sum_{i=1}^{t}\mathfrak q_{\iota\kappa i}(S,Y)g_i,
 \qquad
 \mathfrak q_{\iota\kappa i}g_i\ne0\ \Longrightarrow\
 \LM(\mathfrak q_{\iota\kappa i}g_i)\prec
 \operatorname{lcm}(\LM(g_\iota),\LM(g_\kappa)).          \tag{5.16}\label{5.16}
\]

Let $\mathcal D$ be the finite set of all nonzero denominators occurring
in $G$, \eqref{5.15}, and \eqref{5.16}.  Define
\[
 \rho(S):=\prod_{u\in\mathcal D}u(S),
 \qquad \prod_{u\in\varnothing}u:=1,
 \qquad d:=\deg\rho.                                  \tag{5.17}\label{5.17}
\]
The product of finitely many nonzero polynomials is nonzero, since
their leading coefficients multiply; hence $\rho\ne0$.  By
Lemma~\ref{lem:grid}, lexicographic testing of
\[
                         \{0,1,\ldots,d\}^{e}           \tag{5.18}\label{5.18}
\]
finds $a=(a_1,\ldots,a_e)$ with $\rho(a)\ne0$.

For $M_\kappa:=\LM(g_\kappa)$, monicity gives a finite expression
\[
 g_\kappa(S,Y)=M_\kappa+
 \sum_{Y^\alpha\prec M_\kappa}h_{\kappa\alpha}(S)Y^\alpha. \tag{5.19}\label{5.19}
\]
Since all denominators are nonzero at $a$,
\[
 g_\kappa(a,Y)=M_\kappa+
 \sum_{Y^\alpha\prec M_\kappa}h_{\kappa\alpha}(a)Y^\alpha,
 \qquad \LM(g_\kappa(a,Y))=M_\kappa.                       \tag{5.20}\label{5.20}
\]
Since the denominators are nonzero at $a$, evaluation preserves sums
and products, so the rational-function identities specialize.
In particular, \eqref{5.15} gives
\[
 g_\kappa(a,Y)\mathrel{:} J_a,\qquad f_j(a,Y)\mathrel{:}\langle g_1(a,Y),\ldots,g_t(a,Y)\rangle,
\]
and therefore
\[
                         J_a=\langle g_1(a,Y),\ldots,g_t(a,Y)\rangle.                \tag{5.21}\label{5.21}
\]
Specializing \eqref{5.16}, together with \eqref{5.20}, gives representations
\eqref{4.8} with the leading monomial bound \eqref{4.8a}.  Hence $G(a,Y)$ is a
Gr\"obner basis of $J_a$.

Because $I_L$ is proper, $M_\kappa\ne1$ for every $\kappa$.  If $1\mathrel{:} J_a$, the
Buchberger criterion applied to a $G(a,Y)$-combination of $1$
would give
\[
                         M_\kappa\mid\LM(1)=1
\]
for some $\kappa$, hence $M_\kappa=1$, a contradiction.  Thus $J_a$ is proper.

Finally, \eqref{5.8} and the Gr\"obner property over $L$ give, for every
$k$, an index $\kappa(k)$ such that
\[
 \LM(g_{\kappa(k)})\mid\LM(\widehat h_k)=Y_k^{d_k}.
\]
A monomial dividing a pure power of $Y_k$ is a pure power of $Y_k$; hence
\[
                         M_{\kappa(k)}=Y_k^{e_k},
 \qquad 1\le e_k\le d_k.                              \tag{5.22}\label{5.22}
\]
Equation \eqref{5.20} preserves \eqref{5.22}.  Therefore every standard
monomial $Y^\alpha$ of $G(a,Y)$ satisfies
\[
                         0\le\alpha_k<e_k\quad(1\le k\le \ell),           \tag{5.23}\label{5.23}
\]
so there are at most $D:=\prod_ke_k$ standard monomials.  List these
monomials and compute the remainder coordinate vectors of
$1,Y_k,\ldots,Y_k^D$ for each $k$.  Finite row reduction finds a nontrivial
linear relation among these $D+1$ vectors.  Normalize its highest nonzero
coefficient.  The result is a monic polynomial in $Y_k$ with zero
remainder; the recorded division identities express it in terms of the
generators of $J_a$.  Its degree is positive because $J_a$ is proper.
These are the finite dimensionality data of
Definition~\ref{def:finite-quotient-type}, so $J_a$ is zero-dimensional
and Lemma~\ref{lem:standard-basis}, with $L=K$, constructs the quotient type
$K[Y]/J_a$.
\end{proof}

\section{Traces, nilpotents, and reduced quotients}

\begin{definition}[Trace and nilpotents]
Let $A$ be a finite $K$-algebra type as in
Definition~\ref{def:finite-algebra}.
For $x=\sum_i x_ie_i\mathrel{:} A$, let
\[
 M_x:A\longrightarrow A,\qquad y\longmapsto xy
\]
denote multiplication by $x$.  In the supplied basis its matrix,
also denoted by $M_x$, has entries
\[
                         (M_x)_{kj}=\sum_{i=1}^{s}x_ic_{ij}^{\,k}.
\]
For a square matrix $\mathsf C=(\mathsf C_{ij})_{1\le i,j\le s}$, define
\[
                         \Tr(\mathsf C):=\sum_{i=1}^{s}\mathsf C_{ii}.
\]
Define
\[
                         \Tr_A(x):=\Tr(M_x).             \tag{6.1}\label{6.1}
\]
An element $x$ is nilpotent if $x^q=0$ for some positive integer
$q$.  Write
\[
  x\mathrel{:}\Nil(A)\quad\Longleftrightarrow\quad
 (x\mathrel{:} A)\ \land\ (x\text{ is nilpotent}).
\]
The algebra $A$ is reduced if its only nilpotent element is zero,
equivalently, if $\Nil(A)=0$.
A \emph{minimal polynomial} of $x\mathrel{:} A$ is the least-degree monic polynomial
$m_x(X_0)\mathrel{:} K[X_0]$ satisfying $m_x(x)=0$; it is found by the first linear
dependence among $1,x,\ldots,x^{\dim_KA}$.
\end{definition}

\begin{theorem}[Trace radical]\label{thm:trace-radical}
Let $A\ne0$ be a finite commutative algebra over the characteristic-zero
field $K$.  Define the bilinear form
\[
 \langle x,y\rangle_A:=\Tr_A(xy).                       \tag{6.2}\label{6.2}
\]
For a supplied $x\mathrel{:} A$ and the coordinate basis $(e_1,\ldots,e_s)$,
\[
 \bigwedge_{j=1}^{s}\bigl(\langle x,e_j\rangle_A=0\bigr)
 \quad\Longleftrightarrow\quad x\mathrel{:}\Nil(A).                                               \tag{6.3}\label{6.3}
\]
Thus one finite row reduction on the Gram matrix of \eqref{6.2}
computes a basis of $\Nil(A)$, also a finite generating list of this
ideal type, and
\[
                         B:=A/\Nil(A)                    \tag{6.4}\label{6.4}
\]
is a finite nonzero reduced $K$-algebra.
\end{theorem}

\medskip
\noindent See Appendix~\ref{app:trace-pairing-proof} for the proof.

\begin{remark}[Applying the coordinate quotient to the nilradical]
\label{rem:kernel-quotient}
By Theorem~\ref{thm:trace-radical}, row reduction of
$\Gamma=(\Tr(M_{e_i e_j}))$ gives a basis $(n_1,\ldots,n_{\ell_{\rm nil}})$ of the
ideal type $\Nil(A)$.  Expressing each $e_i n_j$ in this basis supplies
the data for Proposition~\ref{prop:coordinate-quotient}, which constructs
the quotient basis and multiplication table.

The existential exponent in nilpotence also has a finite test.  If
$s=\dim_KA>0$, then $x$ is nilpotent if and only if $x^s=0$.
Compute bases for $\ker M_x^j$ for $0\le j\le s$.
Each basis is expressible in the next, and any change of dimension
increases it by at least one.  Either the last kernel has dimension
$s$, or two successive kernels already have the same solution type.
In the latter case, $M_x^{j+2}v=0$ implies $M_xv\mathrel{:}\ker M_x^{j+1}
=\ker M_x^j$, so the next kernel also agrees; finite induction repeats
this conclusion up to any supplied exponent $q$.
Thus $M_x^q=0$ implies $M_x^s=0$,
and applying this to $1$ gives $x^s=0$.  For the zero algebra the test
is immediate.
\end{remark}

\section{A primitive element by finite search}\label{sec:primitive}

\begin{lemma}[Finite square-free reduction]\label{lem:square-free}
Let $u\mathrel{:} L[X_0]$ be nonzero of degree $d$.  Finite Euclidean divisions compute a
monic polynomial $u_{\mathrm{sf}}$ such that
\[
 u_{\mathrm{sf}}\mid u,
 \qquad u\mid u_{\mathrm{sf}}^{d},
 \qquad \gcd(u_{\mathrm{sf}},u_{\mathrm{sf}}')=1.
\]
If $\gcd(u,u')\ne1$, then $\deg u_{\mathrm{sf}}<\deg u$.
\end{lemma}

\medskip
\noindent See Appendix~\ref{app:square-free-proof} for the proof.

\begin{theorem}[Finite primitive-element construction]
\label{thm:primitive}
Let $B\ne0$ be a finite reduced commutative $K$-algebra of dimension $s$,
generated by $\beta_1,\ldots,\beta_\ell$.  Here the generating data
include polynomials $H_i\mathrel{:} K[Y_1,\ldots,Y_\ell]$ expressing the supplied
basis vectors as $e_i=H_i(\beta_1,\ldots,\beta_\ell)$.  Define
\[
                         E_s:=\frac{s(s-1)}2.             \tag{7.1}\label{7.1}
\]
A search through the finite grid $\{0,1,\ldots,E_s\}^\ell$ finds
$c=(c_1,\ldots,c_\ell)$ such that
\[
 \theta:=\sum_{k=1}^{\ell}c_k\beta_k,
 \qquad B=K[\theta].                                    \tag{7.2}\label{7.2}
\]
Finite row reduction computes a monic polynomial $p\mathrel{:} K[X_0]$ and
$\varphi_k\mathrel{:} K[X_0]$ satisfying
\[
 \deg p=s,\qquad \deg \varphi_k<s,\qquad
 B\cong K[X_0]/\langle p\rangle,\qquad \beta_k=\varphi_k(\theta).             \tag{7.3}\label{7.3}
\]
\end{theorem}

\medskip
\noindent See Appendix~\ref{app:primitive-proof} for the proof.

\begin{remark}[Scalar extension and a univariate quotient]
The type $B_L$ in Appendix~\ref{app:primitive-proof} retains the basis
and multiplication table of $B$, allowing rational-function coefficients
of type $L$.  Specialization requires the denominators used to remain
nonzero.  For monic $p$ of degree $s$, the quotient
$K[X_0]/\langle p\rangle$ has basis
$[1]_{\langle p\rangle},\ldots,[X_0^{s-1}]_{\langle p\rangle}$,
with equality and multiplication computed by Euclidean remainders.
Thus \eqref{7.3} is an isomorphism of finite coordinate algebras.
\end{remark}

\section{Univariate approximation}\label{sec:univariate}

\begin{theorem}[Finite approximate FTA over $K$]\label{thm:univariate}
Let $p(X_0)\mathrel{:} K[X_0]$ be nonzero and nonconstant.  For every
$\eta\mathrel{:}\Q_{>0}$, a finite rational procedure returns $t\mathrel{:} K$ such that
\[
                         \N(p(t))<\eta^2.                \tag{8.1}\label{8.1}
\]
Before receiving $\eta$, the argument determines from the coefficients of
$p$ a positive integer $R_p$ such that every resulting point satisfies
\[
                         \sig(t)\le2R_p.                 \tag{8.2}\label{8.2}
\]
\end{theorem}

\begin{proof}
This is the approximation theorem of the first paper~\cite{FiniteFTA}.
Its construction chooses $R_p$ by a strict rational leading-term
inequality and a mesh by rational variation bounds, then searches a
finite rational square grid.  The proof uses integer crossing numbers
of finite rational polygons and a finite triangulation.  The radius
depends only on $p$; only the mesh depends on $\eta$.
\end{proof}

\section{Simultaneous approximation in one parameter}

\begin{theorem}[Exact one-parameter divisibility]
\label{thm:simultaneous}
Let $a\mathrel{:} K^e$ and let $J_a$ be the proper
zero-dimensional ideal type in $K[Y_1,\ldots,Y_\ell]$ produced by
Theorem~\ref{thm:specialize}.  Let
\[
 A=K[Y]/J_a,\qquad B=A/\Nil(A),
\]
and let $p,\varphi_1,\ldots,\varphi_\ell$ be produced by
Theorem~\ref{thm:primitive}.  Then finite univariate division computes
$s_j(X_0)\mathrel{:} K[X_0]$ such that
\[
 f_j(a,\varphi_1(X_0),\ldots,\varphi_\ell(X_0))=p(X_0)s_j(X_0)
 \qquad(1\le j\le m).                                  \tag{9.1}\label{9.1}
\]
For every $\varepsilon\mathrel{:}\Q_{>0}$, one call to
Theorem~\ref{thm:univariate} produces $t\mathrel{:} K$ satisfying
\[
 \sum_{j=1}^{m}
 \N\bigl(f_j(a,\varphi_1(t),\ldots,\varphi_\ell(t))\bigr)
 <\varepsilon^2.                                       \tag{9.2}\label{9.2}
\]
\end{theorem}

\begin{proof}
Let
\[
 \alpha_k:=[Y_k]\mathrel{:} A,
 \qquad \beta_k:=[\alpha_k]_{\Nil(A)}\mathrel{:} B.                \tag{9.2a}\label{9.2a}
\]
The definitions of the two quotients give
\[
 f_j(a,\alpha_1,\ldots,\alpha_\ell)=0\text{ in }A,
 \qquad
 f_j(a,\beta_1,\ldots,\beta_\ell)=0\text{ in }B.          \tag{9.2b}\label{9.2b}
\]
Let $\theta$ be the element of Theorem~\ref{thm:primitive}.  Then
\[
                         \beta_k=\varphi_k(\theta),
 \qquad B\cong K[X_0]/\langle p\rangle,\quad [X_0]_{\langle p\rangle}\longmapsto\theta.       \tag{9.2c}\label{9.2c}
\]
Define
\[
                         g_j(X_0):=f_j(a,\varphi_1(X_0),\ldots,\varphi_\ell(X_0))\mathrel{:} K[X_0].  \tag{9.2d}\label{9.2d}
\]
Equations \eqref{9.2b}--\eqref{9.2c} give $g_j(\theta)=0$.  Finite
univariate division by the monic polynomial $p$ gives
\[
                         g_j(X_0)=p(X_0)s_j(X_0)+r_j(X_0),
 \qquad \deg r_j<\deg p=s.                             \tag{9.2e}\label{9.2e}
\]
At $X_0=\theta$, one has $r_j(\theta)=0$.  Write
\[
                         r_j(X_0)=\sum_{i=0}^{s-1}r_{ji}X_0^i.
\]
Since $(1,\theta,\ldots,\theta^{s-1})$ is a basis of $B$,
\[
                         \sum_{i=0}^{s-1}r_{ji}\theta^i=0
 \Longrightarrow r_{j0}=\cdots=r_{j,s-1}=0.            \tag{9.2f}\label{9.2f}
\]
Thus $r_j=0$, and \eqref{9.2e} is exactly \eqref{9.1}.

Compute $R_p$ from Theorem~\ref{thm:univariate}, let $b_{\rm bd,p}:=2R_p$, and define
\[
 C_j:=\|s_j\|_{b_{\rm bd,p}},\qquad
 C:=\sum_{j=1}^{m}C_j^2,\qquad
 \eta_{\rm app}:=\frac{\varepsilon}{1+C}.                       \tag{9.3}\label{9.3}
\]
These are explicit nonnegative rationals and $\eta_{\rm app}>0$.  Apply
Theorem~\ref{thm:univariate} to $(p,\eta_{\rm app})$; the polynomial $p$ is
nonconstant because $\deg p=\dim_KB\ge1$.  It returns $t$ with
$\sig(t)\le b_{\rm bd,p}$ and $\N(p(t))<\eta_{\rm app}^2$.  Write
\[
                         s_j(X_0)=\sum_{i=0}^{v_j}u_{ji}X_0^i.
\]
Then
\[
 \sig(s_j(t))
 \le\sum_{i=0}^{v_j}\sig(u_{ji})\sig(t)^i
 \le\sum_{i=0}^{v_j}\sig(u_{ji})b_{\rm bd,p}^i
 =C_j,
 \qquad \N(s_j(t))\le C_j^2.                           \tag{9.3a}\label{9.3a}
\]
Let
$\Phi(t):=(\varphi_1(t),\ldots,\varphi_\ell(t))$.  Multiplicativity of $\N$ and
\eqref{9.1} give
\begin{align*}
 \sum_{j=1}^{m}\N(f_j(a,\Phi(t)))
 &=\N(p(t))\sum_{j=1}^{m}\N(s_j(t))\cr
 &\le\eta_{\rm app}^2C
 =\varepsilon^2\frac{C}{(1+C)^2}
 <\varepsilon^2,                                       \tag{9.4}\label{9.4}
\end{align*}
because $(1+C)^2-C=1+C+C^2>0$.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the variable order, use degree--lexicographic monomial order,
and examine each finite list of critical pairs in lexicographic order.
Theorem~\ref{thm:finiteGB}, with $L=K$, computes
\[
 G=\mathsf A F,\qquad F=\mathsf B G,\qquad \langle F\rangle=\langle G\rangle.       \tag{10.1}\label{10.1}
\]
If $g_\kappa=c\mathrel{:} K^\times$, then
\[
 1=c^{-1}g_\kappa
   =\sum_{j=1}^{m}c^{-1}\mathsf A_{\kappa j}f_j,             \tag{10.2}\label{10.2}
\]
which is alternative \textup{(i)}.  If no such $g_\kappa$ occurs, the last
assertion of Theorem~\ref{thm:finiteGB} gives
\[
                         \neg(1\mathrel{:}I),\qquad I:=\langle F\rangle.         \tag{10.3}\label{10.3}
\]

Apply Theorem~\ref{thm:specialize}; if no $Y$-variables remain, then
all the $f_j$ vanish and $z=0$ gives alternative \textup{(ii)}.
Otherwise, Lemma~\ref{lem:standard-basis} and
Theorems~\ref{thm:trace-radical}, \ref{thm:primitive}, and
\ref{thm:simultaneous} give an approximate common zero in the reordered
coordinates; restoring the original variable order yields
$z\mathrel{:} K^n$ with $\mathcal N_F(z)<\varepsilon^2$, proving
alternative \textup{(ii)}.
\end{proof}

\appendix

\section{The trace pairing and the nilradical}
\label{app:trace-pairing-proof}

\begin{lemma}[Nilpotent endomorphisms have zero trace]
\label{lem:app-nilpotent-trace}
If \(\mathsf T^q=0\) on a finite-dimensional \(L\)-vector space \(\mathcal V\), then
\[
                         \Tr(\mathsf T)=0.                      \tag{A.1}\label{A.1}
\]
\end{lemma}

\begin{proof}
The zero-dimensional case is immediate.  Otherwise take $q\ge1$ and
let $\mathcal K_j$ denote the coordinate solution type of $\mathsf T^jv=0$.
Starting with the empty basis $\mathcal B_0$, row reduction successively
constructs bases
\[
 \mathcal B_j=(\mathcal B_{j-1},w_{j,1},\ldots,w_{j,d_j}),
 \qquad 1\le j\le q.                                  \tag{A.2}\label{A.2}
\]
Indeed, each vector already in $\mathcal B_{j-1}$ satisfies $\mathsf T^jv=0$;
append independent columns from a computed basis of $\ker \mathsf T^j$ until
a basis of that solution type is obtained.  Since $\mathsf T^q=0$,
$\mathcal B_q$ is a basis of $\mathcal V$.

For each newly appended vector, the identity
$\mathsf T^{j-1}(\mathsf T w_{j,a})=\mathsf T^jw_{j,a}=0$ gives, by row reduction, coefficients
such that
\[
 \mathsf T w_{j,a}=\sum_{b\in\mathcal B_{j-1}}c_{b,j,a}b.
                                                        \tag{A.3}\label{A.3}
\]
Thus the image of every vector in the ordered basis $\mathcal B_q$
is a linear combination of earlier basis vectors.  Its matrix has
zero diagonal.  Since trace is the sum of diagonal entries and is
invariant under change of basis, this gives \eqref{A.1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace-radical}]
For $u,v\mathrel{:} A$, associativity gives
\[
                         M_uM_v=M_{uv},
 \qquad M_u^q=M_{u^q}.                                 \tag{6.2a}\label{6.2a}
\]
Suppose $x^q=0$.  For every $y\mathrel{:} A$, commutativity and \eqref{6.2a} give
\[
                         (xy)^q=x^qy^q=0,
 \qquad M_{xy}^q=0.                                   \tag{6.2b}\label{6.2b}
\]
Lemma~\ref{lem:app-nilpotent-trace}, applied to \(\mathsf T=M_{xy}\), gives
\[
                         \langle x,y\rangle_A=\Tr(M_{xy})=0
                         \quad(y\mathrel{:} A).                 \tag{6.2e}\label{6.2e}
\]
Thus nilpotent elements satisfy the kernel condition in \eqref{6.3}.

Conversely, let $x$ be nonnilpotent, and let $n_0:=\dim_KA$.  The $n_0+1$
vectors
\[
                         1,x,x^2,\ldots,x^{n_0}
\]
are linearly dependent.  Let $m_x(X_0)$ be their least-degree monic relation.
For every $g\mathrel{:} K[X_0]$, Euclidean division gives
\[
 g=\mathfrak q_gm_x+r_g,\qquad \deg r_g<\deg m_x,
\]
and therefore
\[
                         g(x)=0\quad\Longleftrightarrow\quad m_x\mid g.       \tag{6.5}\label{6.5}
\]
Indeed, $g(x)=0$ implies $r_g(x)=0$, and minimality forces $r_g=0$.

Extract the highest power of $X_0$ dividing $m_x$:
\[
                         m_x(X_0)=X_0^qh(X_0),
 \qquad q\ge0,\quad h(0)\ne0,\quad\deg h>0.          \tag{6.6}\label{6.6}
\]
The last inequality follows because $h\mathrel{:} K^\times$ would give $x^q=0$.
Since $\gcd(X_0^q,h)=1$, the Euclidean algorithm computes
\[
                         u_0(X_0)X_0^q+v_0(X_0)h(X_0)=1. \tag{6.7}\label{6.7}
\]
Define
\[
                         g(X_0):=u_0(X_0)X_0^q,
 \qquad \mathfrak e:=g(x).                                       \tag{6.8}\label{6.8}
\]
Equation \eqref{6.7} gives
\[
 X_0^q\mid g,\qquad h\mid(g-1).
\]
Hence
\[
 X_0^q\mid(g^2-g),\qquad h\mid(g^2-g),
 \qquad m_x=X_0^qh\mid(g^2-g),                        \tag{6.9}\label{6.9}
\]
where the last divisibility follows from $\gcd(X_0^q,h)=1$.
Equation \eqref{6.5} yields
\[
                         \mathfrak e^2=\mathfrak e,
 \qquad h(x)\mathfrak e=u_0(x)m_x(x)=0.                          \tag{6.10}\label{6.10}
\]
If $\mathfrak e=0$, then \eqref{6.5} gives $m_x\mid u_0X_0^q$.  Coprimality gives
$h\mid u_0$: if \(a_0X_0^q+b_0h=1\), then
\[
                         u_0=a_0u_0X_0^q+b_0u_0h,
\]
and both terms on the right are divisible by \(h\).  Hence both terms on
the left of \eqref{6.7} are divisible by $h$.
This would give $h\mid1$, contrary to $\deg h>0$.  Therefore
\[
                         \mathfrak e^2=\mathfrak e,\qquad \mathfrak e\ne0,\qquad h(x)\mathfrak e=0.           \tag{6.11}\label{6.11}
\]

Since $h(0)\ne0$, one has $\gcd(X_0,h)=1$.  Compute
\[
                         w(X_0)X_0+z(X_0)h(X_0)=1       \tag{6.12}\label{6.12}
\]
and let $b:=w(x)\mathfrak e$.  Equations \eqref{6.11}--\eqref{6.12} give
\[
                         xb=w(x)x\mathfrak e=(1-z(x)h(x))\mathfrak e=\mathfrak e.     \tag{6.13}\label{6.13}
\]
The idempotence of $\mathfrak e$ gives, for every $a\mathrel{:} A$,
\[
                         a=\mathfrak e a+(a-\mathfrak e a),
 \qquad \mathfrak e a\mathrel{:}\operatorname{im}M_{\mathfrak e},\quad a-\mathfrak e a\mathrel{:}\ker M_{\mathfrak e}.
\]
Moreover,
\[
 v=\mathfrak e u,\quad M_{\mathfrak e} v=0
 \quad\Longrightarrow\quad v=\mathfrak e u=\mathfrak e^2u=\mathfrak e v=0.
\]
Thus
\[
                         A=\operatorname{im}M_{\mathfrak e}\oplus\ker M_{\mathfrak e}.         \tag{6.14}\label{6.14}
\]
In an adapted basis,
\[
                         M_{\mathfrak e}=\operatorname{diag}(\mathsf I_m,0),
 \qquad m:=\dim_K\operatorname{im}M_{\mathfrak e}\ge1.             \tag{6.15}\label{6.15}
\]
Here $m\ge1$ because $\mathfrak e=M_{\mathfrak e}(1)\ne0$.  Characteristic zero gives
\[
                         \langle x,b\rangle_A
                         =\Tr(M_{xb})=\Tr(M_{\mathfrak e})=m\ne0.  \tag{6.16}\label{6.16}
\]
Writing $b$ in the supplied basis shows that at least one
$\langle x,e_j\rangle_A$ is nonzero.  Thus a nonnilpotent element does
not satisfy the left-hand condition of \eqref{6.3}.
Together with \eqref{6.2e}, this proves \eqref{6.3}.

For a basis $(e_1,\ldots,e_{n_0})$, define the Gram matrix
\[
                         \Gamma_{ij}:=\Tr(M_{e_ie_j}).  \tag{6.17}\label{6.17}
\]
For $x=\sum_i x_ie_i$,
\[
                         \langle x,e_j\rangle_A
                         =\sum_{i=1}^{n_0}x_i\Gamma_{ij}. \tag{6.18}\label{6.18}
\]
Hence finite row reduction of $\Gamma$ computes the coordinate kernel in
\eqref{6.3}.

The nilpotents form an ideal.  If $x^q=0$, then $(ax)^q=0$; if additionally
$y^\ell=0$, then
\[
 (x+y)^{q+\ell-1}
 =\sum_{j=0}^{q+\ell-1}\binom{q+\ell-1}{j}x^jy^{q+\ell-1-j}=0,  \tag{6.19}\label{6.19}
\]
because every summand contains either $x^q$ or $y^\ell$.  Its computed
$K$-basis therefore also generates it as an ideal type in $A$.
Row reduction expresses each product of a basis vector of $A$ with
one of these generators in the same ideal basis.
Thus \eqref{6.4} is defined by the finite coordinate construction of
Proposition~\ref{prop:coordinate-quotient}, whose hypotheses have now
been established.  Its unit is nonzero because $1$ is not nilpotent.
Finally,
\[
 [x]_{\Nil(A)}^q=0
 \Longrightarrow (x^q\mathrel{:}\Nil(A))
 \Longrightarrow x^{qv}=0\text{ for some }v
 \Longrightarrow [x]_{\Nil(A)}=0.                         \tag{6.20}\label{6.20}
\]
Therefore $B$ is reduced.

For an explicit multiplication table, let $(n_1,\ldots,n_{\ell_{\rm nil}})$ be the basis
of $\Nil(A)$ returned by row reduction of $\Gamma$.  Extend it, again by row
reduction, to a basis
\[
                         (n_1,\ldots,n_{\ell_{\rm nil}},b_1,\ldots,b_s)
                         \quad\text{of }A.              \tag{6.21}\label{6.21}
\]
For each $i,j$, multiplication in $A$ and coordinate reduction in
\eqref{6.21} give unique scalars
\[
 b_ib_j=\sum_{\lambda=1}^{\ell_{\rm nil}}u_{ij}^{\,\lambda}n_\lambda
         +\sum_{k=1}^{s}d_{ij}^{\,k}b_k.                \tag{6.22}\label{6.22}
\]
Writing $\overline b_k:=[b_k]_{\Nil(A)}$ for the quotient coordinate
vector represented by $b_k$ gives
\[
 B=\bigoplus_{k=1}^{s}K\cdot\overline b_k,\qquad
 \overline b_i\,\overline b_j
   =\sum_{k=1}^{s}d_{ij}^{\,k}\overline b_k.            \tag{6.23}\label{6.23}
\]
Thus \eqref{6.17}, \eqref{6.21}, and \eqref{6.22} compute $B$ solely by
finite matrix operations.
\end{proof}

\section{Square-free reduction and the primitive element}
\label{app:primitive-details}

\subsection{Square-free reduction}
\label{app:square-free-proof}

\begin{proof}[Proof of Lemma~\ref{lem:square-free}]
Normalize $u$ to be monic; this preserves its divisibility relations
up to nonzero constant factors.  We construct the required polynomial
by induction on $d=\deg u$.  If $d=0$, take $u_{\mathrm{sf}}=1$.
For $d>0$, compute $g=\gcd(u,u')$.  If $g=1$, take
$u_{\mathrm{sf}}=u$; then $u\mid u^d$.

Suppose $g\ne1$.  Characteristic zero gives $u'\ne0$, so
\[
 u=gv,\qquad 0<\deg g<d,\qquad 0<\deg v<d.
                                                        \tag{7.0a}\label{7.0a}
\]
Apply the induction hypothesis to $g$ and $v$, obtaining monic
polynomials $a,b$ with
\[
 a\mid g,\quad g\mid a^{\deg g},\quad \gcd(a,a')=1,
 \qquad
 b\mid v,\quad v\mid b^{\deg v},\quad \gcd(b,b')=1.
\]
Compute $c=\gcd(a,b)$, write $a=ca_1$, $b=cb_1$, and set
\[
                         h:=a_1b=\frac{ab}{c}.
                                                        \tag{7.0b}\label{7.0b}
\]
These are finite Euclidean computations.  The identities
$a'=c'a_1+ca_1'$ and $\gcd(a,a')=1$ imply
$\gcd(a_1,c)=\gcd(a_1,a_1')=1$.
Dividing a B\'ezout identity for $a,b$ by $c$ gives
$\gcd(a_1,b_1)=1$, hence $\gcd(a_1,b)=1$.
For $h'=a_1'b+a_1b'$, these coprimality relations and
$\gcd(b,b')=1$ give
$\gcd(a_1,h')=\gcd(b,h')=1$, and therefore $\gcd(h,h')=1$.

Since $a\mid g$ and $b\mid v$, one has $h\mid ab\mid gv=u$.
Also $a\mid h$ and $b\mid h$, so
\[
 u=gv\mid a^{\deg g}b^{\deg v}\mid h^{\deg g+\deg v}=h^d.
                                                        \tag{7.0}\label{7.0}
\]
Take $u_{\mathrm{sf}}=h$.  If $\deg h=d$, the monic divisibility
$h\mid u$ forces $h=u$, contradicting $\gcd(u,u')\ne1$.
Thus $\deg h<d$ in this case.  Each recursive call has smaller
positive degree, so the construction terminates by finite induction.
\end{proof}

\subsection{Formal coefficient differentiation}

\begin{lemma}[Derivations of a formal rational-function field]
\label{lem:app-formal-derivative}
Let \(L=K(X_1,\ldots,X_\ell)\).  For \(f,g\mathrel{:} K[X]\), \(g\ne0\), the rule
\[
 \partial_k\!\left(\frac fg\right)
 :=\frac{(\partial_kf)g-f(\partial_kg)}{g^2}             \tag{B.1}\label{B.1}
\]
is independent of the representation \(f/g\).  It satisfies
\[
 \partial_k(u+v)=\partial_ku+\partial_kv,\qquad
 \partial_k(uv)=(\partial_ku)v+u(\partial_kv).           \tag{B.2}\label{B.2}
\]
For a finite \(K\)-algebra \(B\) with basis \((e_1,\ldots,e_s)\) and
multiplication table \(e_ie_j=\sum_k m_{ij}^{\,k}e_k\), let \(B_L=L^s\)
carry the same multiplication table over \(L\).  The coefficientwise extension
\[
 \partial_k\!\left(\sum_i\lambda_i e_i\right)
 :=\sum_i(\partial_k\lambda_i)e_i
 \qquad(\lambda_i\mathrel{:} L)                               \tag{B.3}\label{B.3}
\]
also satisfies \eqref{B.2}.
\end{lemma}

\begin{proof}
If \(f/g=h/u\), then
\[
                         fu=gh.                         \tag{B.4}\label{B.4}
\]
Differentiate \eqref{B.4}:
\[
 (\partial_kf)u+f(\partial_ku)
 =(\partial_kg)h+g(\partial_kh).                        \tag{B.5}\label{B.5}
\]
After passage to the common denominator \(g^2u^2\), equations
\eqref{B.4}--\eqref{B.5} give
\[
 \frac{(\partial_kf)g-f(\partial_kg)}{g^2}
 =
 \frac{(\partial_kh)u-h(\partial_ku)}{u^2}.              \tag{B.6}\label{B.6}
\]
Thus \eqref{B.1} is well-defined.  Direct expansion with the finite fraction
rules for addition and multiplication proves \eqref{B.2}.  For \eqref{B.3}, the constants
\(m_{ij}^{\,k}\mathrel{:} K\) have derivative zero; expansion of both sides of
the product rule in the basis \((e_k)\) gives equality coordinatewise.
\end{proof}

\subsection{Primitive-element construction}
\label{app:primitive-proof}

\begin{proof}[Proof of Theorem~\ref{thm:primitive}]
Fix a $K$-basis $(e_1,\ldots,e_s)$ of $B$, and write
\[
                         e_ie_j=\sum_{k=1}^{s}m_{ij}^{\,k}e_k,
 \qquad m_{ij}^{\,k}\mathrel{:} K.                            \tag{7.3a}\label{7.3a}
\]
Introduce formal variables $X=(X_1,\ldots,X_\ell)$ and define
\[
 L:=K(X_1,\ldots,X_\ell),
 \qquad B_L:=L^s,
 \qquad \dim_LB_L=s.                                  \tag{7.3b}\label{7.3b}
\]
Here $L^s$ denotes the coordinate type of $s$-tuples over $L$,
written $\sum_{i=1}^{s}\lambda_ie_i$, with multiplication given by
\eqref{7.3a}.

Let $\Gamma=(\Tr(M_{e_ie_j}))$.  Since $B$ is reduced,
Theorem~\ref{thm:trace-radical} gives
\[
                         \ker_K\Gamma=0,
 \qquad \det\Gamma\ne0.                               \tag{7.3c}\label{7.3c}
\]
The same determinant is nonzero in $L$, so $\ker_L\Gamma=0$.  If
$u\mathrel{:} B_L$ is nilpotent, the calculation \eqref{6.2b}--\eqref{6.2e}, now
over $L$, gives
\[
                         \Tr(M_{uv})=0\quad(v\mathrel{:} B_L).
\]
Thus the coordinate vector of $u$ belongs to $\ker_L\Gamma$, and $u=0$.
Therefore
\[
                         \Nil(B_L)=0.                  \tag{7.3d}\label{7.3d}
\]

Define the formal linear combination
\[
                         \Theta:=\sum_{k=1}^{\ell}X_k\beta_k\mathrel{:} B_L.     \tag{7.3e}\label{7.3e}
\]
The $s+1$ vectors $1,\Theta,\ldots,\Theta^s$ are linearly dependent over
$L$.  Finite row reduction gives their least-degree monic relation
\[
 \mu(X_0)=X_0^d+\sum_{j=0}^{d-1}a_j(X)X_0^j\mathrel{:} L[X_0],
 \qquad 1\le d\le s,\qquad \mu(\Theta)=0.             \tag{7.3f}\label{7.3f}
\]
For every $g\mathrel{:} L[X_0]$, Euclidean division by $\mu$ and minimality give
\[
                         g(\Theta)=0\quad\Longleftrightarrow\quad\mu\mid g.  \tag{7.3g}\label{7.3g}
\]

We claim $\gcd(\mu,\mu')=1$.  Otherwise
Lemma~\ref{lem:square-free}, applied over $L$ with
\[
                         \nu:=\mu_{\mathrm{sf}},
\]
gives
\[
                         0\ne\nu,\qquad\deg\nu<d,
 \qquad \mu\mid\nu^d.                                \tag{7.3h}\label{7.3h}
\]
Consequently
\[
                         \nu(\Theta)^d=0.
\]
Equation \eqref{7.3d} gives $\nu(\Theta)=0$, whereas
\eqref{7.3g} and $\deg\nu<\deg\mu$ give $\nu(\Theta)\ne0$, a contradiction.
Hence
\[
                         \gcd(\mu,\mu')=1.             \tag{7.3i}\label{7.3i}
\]
Euclidean back-substitution computes $u_0,v_0\mathrel{:} L[X_0]$ with
\[
                         u_0(X_0)\mu(X_0)+v_0(X_0)\mu'(X_0)=1.
\]
At $X_0=\Theta$ this becomes
\[
                         v_0(\Theta)\mu'(\Theta)=1,
 \qquad \mu'(\Theta)^{-1}=v_0(\Theta)\mathrel{:} L[\Theta].   \tag{7.3j}\label{7.3j}
\]

Use the derivation of Lemma~\ref{lem:app-formal-derivative}.  Thus, for
$f,g\mathrel{:} K[X]$ with $g\ne0$,
\[
 \partial_k\left(\frac fg\right)
 :=\frac{(\partial_kf)g-f(\partial_kg)}{g^2},
 \qquad \partial_k:=\frac{\partial}{\partial X_k}.    \tag{7.3k}\label{7.3k}
\]
By Lemma~\ref{lem:app-formal-derivative}, this is well-defined, obeys the
product rule, and extends coefficientwise to $B_L$ with $\partial_k(e_i)=0$.
Equation \eqref{7.3e} gives
\[
                         \partial_k\Theta=\beta_k.     \tag{7.3l}\label{7.3l}
\]
Differentiate the expanded identity
\[
                         \Theta^d+\sum_{j=0}^{d-1}a_j(X)\Theta^j=0.
\]
The finite product rule gives
\[
 \begin{aligned}
 0
 &=d\Theta^{d-1}\beta_k
   +\sum_{j=0}^{d-1}(\partial_ka_j)(X)\Theta^j
   +\sum_{j=1}^{d-1}j a_j(X)\Theta^{j-1}\beta_k\\
 &=\mu'(\Theta)\beta_k+(\partial_k\mu)(\Theta).
 \end{aligned}                                         \tag{7.3m}\label{7.3m}
\]
Set $r_k(X_0):=-v_0(X_0)(\partial_k\mu)(X_0)\mathrel{:} L[X_0]$.
Equations \eqref{7.3j}--\eqref{7.3m} give
\[
 \boxed{\displaystyle
 \beta_k=-v_0(\Theta)(\partial_k\mu)(\Theta)=r_k(\Theta)}
 \qquad(1\le k\le \ell).                                \tag{7.4}\label{7.4}
\]
The generating property of $\beta_1,\ldots,\beta_\ell$ gives, for
each vector of the fixed basis, a finite polynomial expression
$e_i=H_i(\beta_1,\ldots,\beta_\ell)$.  Substitute the polynomials $r_k$
from \eqref{7.4} and divide $H_i(r_1(X_0),\ldots,r_\ell(X_0))$ by
$\mu(X_0)$.  Since $\mu(\Theta)=0$, the remainders give coefficients
$w_{ji}\mathrel{:} L$ with
\[
 e_i=\sum_{j=0}^{d-1}w_{ji}\Theta^j\qquad(1\le i\le s).
\]
Conversely, the multiplication table computes the coordinates
$\Theta^j=\sum_{i=1}^{s}u_{ij}e_i$ for $0\le j<d$.
Form the two finite matrices
\[
 \mathsf U=(u_{ij})_{\substack{1\le i\le s\\0\le j<d}},
 \qquad \mathsf W=(w_{ji})_{\substack{0\le j<d\\1\le i\le s}}.
\]
Substituting the coordinates of the powers into the expressions for
the $e_i$, uniqueness of coordinates in the fixed basis gives
\[
                         \mathsf U\mathsf W=\mathsf I_s,\qquad
 s=\operatorname{rank}(\mathsf U\mathsf W)\le d\le s.                  \tag{7.4a}\label{7.4a}
\]
The last inequality follows from \eqref{7.3f}.  Moreover, minimality of $\mu$ shows that
$1,\Theta,\ldots,\Theta^{d-1}$ are linearly independent, since a
nonzero relation among them would have degree below $d$.
Consequently
\[
 d=s,\qquad
 (1,\Theta,\ldots,\Theta^{s-1})\text{ is an }L\text{-basis of }B_L.
                                                        \tag{7.4b}\label{7.4b}
\]

For $0\le j<s$, write the coordinates of $\Theta^j$ in the fixed basis:
\[
                         \Theta^j=\sum_{i=1}^{s}v_{ij}(X)e_i,
 \qquad v_{ij}(X)\mathrel{:} K[X_1,\ldots,X_\ell].               \tag{7.4c}\label{7.4c}
\]
The entries are polynomials, not rational functions: expansion of
\eqref{7.3e} and repeated use of \eqref{7.3a} give
\[
                         \deg v_{ij}\le j.             \tag{7.4d}\label{7.4d}
\]
Let
\[
 \mathsf V(X):=(v_{ij}(X))_{\substack{1\le i\le s\\0\le j<s}},
 \qquad h(X):=\det \mathsf V(X).                               \tag{7.5}\label{7.5}
\]
By \eqref{7.4b}, the columns are linearly independent over $L$; hence
\[
                         h(X)\mathrel{:} K[X_1,\ldots,X_\ell],\qquad h(X)\ne0.               \tag{7.5a}\label{7.5a}
\]
Every summand in the determinant chooses one entry from each column, so
\[
 \deg h\le\sum_{j=0}^{s-1}j
 =\frac{s(s-1)}2=E_s.                                  \tag{7.5b}\label{7.5b}
\]
Lemma~\ref{lem:grid} finds, by at most $(E_s+1)^\ell$ tests,
\[
                         c\in\{0,1,\ldots,E_s\}^\ell,
 \qquad h(c)\ne0.                                     \tag{7.5c}\label{7.5c}
\]
Under $X\mapsto c$, the columns of $\mathsf V(c)$ are the coordinates of
\[
                         1,\theta,\ldots,\theta^{s-1},
 \qquad \theta=\sum_{k=1}^{\ell}c_k\beta_k.               \tag{7.5d}\label{7.5d}
\]
Since $\det \mathsf V(c)\ne0$, these $s$ vectors form a $K$-basis of $B$, and
$B=K[\theta]$.

Finite row reduction in this basis gives unique coefficients
\[
 \theta^s=\sum_{j=0}^{s-1}a_j\theta^j,
 \qquad
 \beta_k=\sum_{j=0}^{s-1}b_{kj}\theta^j.              \tag{7.6}\label{7.6}
\]
Define
\[
 p(X_0):=X_0^s-\sum_{j=0}^{s-1}a_jX_0^j,
 \qquad \varphi_k(X_0):=\sum_{j=0}^{s-1}b_{kj}X_0^j.             \tag{7.7}\label{7.7}
\]
Then $p(\theta)=0$ and $\beta_k=\varphi_k(\theta)$.  No nonzero polynomial of
degree below $s$ annihilates $\theta$, because
$1,\theta,\ldots,\theta^{s-1}$ are linearly independent.  For any supplied $g\mathrel{:} K[X_0]$, divide $g$ by $p$ and evaluate its
remainder at $\theta$.  This defines the finite coordinate map
\[
 \begin{aligned}
 \Psi:K[X_0]/\langle p\rangle&\longrightarrow B,\\
 [g]_{\langle p\rangle}&\longmapsto g(\theta).
 \end{aligned}                                         \tag{7.8}\label{7.8}
\]
Changing the representative by a multiple of $p$ leaves its value
unchanged because $p(\theta)=0$, and evaluation preserves the algebra
operations.  The map sends the finite coordinate basis
$([1]_{\langle p\rangle},\ldots,[X_0^{s-1}]_{\langle p\rangle})$
to $(1,\theta,\ldots,\theta^{s-1})$; its inverse is obtained by solving
for coordinates in this basis.  Hence $\Psi$ is the asserted algebra
isomorphism between two finite-dimensional coordinate types.
\end{proof}

\section*{Acknowledgments}

We acknowledge the use of the Math AI agents Rethlas and Archon
(developed by Bin Dong's group at Peking University), utilizing
GPT-5.6-sol and Deepseek-V4-Flash, to assist in reasoning and verification
for portions of this work. All outputs were independently evaluated and
refined by the authors, who retain full responsibility for the results.


\begin{thebibliography}{9}

\bibitem{BeckerWeispfenning}
Thomas Becker and Volker Weispfenning, in cooperation with Heinz Kredel,
\emph{Gr\"obner Bases: A Computational Approach to Commutative Algebra},
Graduate Texts in Mathematics 141, Springer, 1993.

\bibitem{FiniteFTA}
Liang Zhang and Xiaohua (Michael) Xuan,
\emph{An Elementary Proof of Fundamental Theorem of Algebra over
Rationals}, Hexagon preprint, hexagon:2611.00320v1, 2026.
\url{https://hexagonmath.org/2611.00320v1}.

\bibitem{Wildberger2005}
N.~J. Wildberger,
\emph{Divine Proportions: Rational Trigonometry to Universal Geometry},
Wild Egg Pty Ltd, Australia, 2005.
ISBN 0-9757492-0-X.

\bibitem{WildbergerFTA}
N.~J. Wildberger,
\emph{What is the Fundamental Theorem of Algebra, Really?},
Abstract Algebra Math Foundations 217, online lecture, 2017.
\url{https://www.youtube.com/watch?v=qoSGtoy7DlI}.

\bibitem{BasuVelleman2017}
S.~Basu and D.~J. Velleman,
On Gauss's first proof of the fundamental theorem of algebra,
\emph{The American Mathematical Monthly} \textbf{124} (2017), no.~8,
688--694.

\bibitem{Stevens2023}
J.~Stevens,
\emph{Early proofs of Hilbert's Nullstellensatz},
arXiv:2309.14024, 2023.
\url{https://arxiv.org/abs/2309.14024}.

\bibitem{Hilbert1893}
D.~Hilbert,
Ueber die vollen Invariantensysteme,
\emph{Mathematische Annalen} \textbf{42} (1893), 313--373.
\url{https://doi.org/10.1007/BF01444162}.

\end{thebibliography}
\end{document}